\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{microtype}
\usepackage{graphicx,tikz}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\definecolor{linkblue}{HTML}{1C5CAB}
\definecolor{citegreen}{HTML}{0F7A53}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=citegreen,urlcolor=linkblue]{hyperref}
\usepackage[nameinlink,capitalise,noabbrev]{cleveref}

\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.2em,itemsep=2pt,topsep=4pt}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\E}{\mathcal{E}}
\newcommand{\HH}{\widetilde{H}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Sph}{\mathbb{S}}
\newcommand{\lam}[2]{\lambda_{#1}^{(#2)}}
\newcommand{\dx}{\,\mathrm{d}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\lcm}{\operatorname{lcm}}

\title[Payne's inequality and polyharmonic spectra]{Payne's inequality on symmetric domains and sharp index shifts for polyharmonic spectra of balls}
\date{27 December 2026}
\author{Eren Ercan}
\email{eren321@gmail.com}

\hypersetup{pdfauthor={Eren Ercan},pdftitle={Payne's inequality on symmetric domains and sharp index shifts for polyharmonic spectra of balls}}
\begin{document}
\begin{abstract}
Let $\lambda_k(\Omega)$ be the Dirichlet eigenvalues of the Laplacian on an open set $\Omega\subset\R^d$ of finite measure, and let $\Lambda_k(\Omega)$ be the eigenvalues of the buckling problem $\Delta^2u=-\Lambda\Delta u$.
Payne conjectured that $\lambda_{k+1}(\Omega)\le\Lambda_k(\Omega)$ for every $k$, and Levitin and Polterovich proved this for bounded planar open sets and all odd $k$.
We prove it for all odd $k$ if $\Omega\subset\R^d$ is symmetric with respect to $d-2$ pairwise orthogonal hyperplanes.
In $\R^3$ one plane of symmetry is enough, and so is every other symmetry that reverses the orientation.
The conjecture also holds for all odd $k$ if $\Omega$ is centrally symmetric, in every dimension, and for every $k$ that is not divisible by the prime $p$ if $\Omega$ has a symmetry of order $p^a$ that fixes only the origin.
For domains in $\C^q$ that are invariant under a circle action with no nonzero fixed vector, and for all $O(d)$-invariant sets, it holds for every $k$, in the stronger forms $\lambda_{k+2}\le\Lambda_k$ and $\lambda_{k+d}\le\Lambda_k$.
All these inequalities are proved for the problems $(-\Delta)^mu=\lambda(-\Delta)^{m-t}u$ of consecutive orders $m$ and $m+1$, for which the conjecture is due to Buoso and Freitas.
The proofs compare two spaces of trial functions, which are related by the Dirac operator.
On balls the shift $d$ is optimal. We find the optimal shift for every integer increment of the order and prove its asymptotic growth. We show that the spectrum of every order is a union of radial spectra of $(-\Delta)^t$ in the dimensions $d+2(m-t)+2\ell$, that these radial spectra strictly interlace, and that the first eigenvalue is simple with a positive eigenfunction. This resolves the simplicity and interlacing questions of Buoso and Freitas. The index comparisons and radial interlacing extend to real orders.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\clearpage\begin{table}[!ht]
\centering\small
\renewcommand{\arraystretch}{1.24}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.25cm}>{\raggedright\arraybackslash}p{9.0cm}l@{}}
\toprule
Object & Statement, for all integers $1\le t\le m$ & Reference\\
\midrule
Sets in $\R^d$ with $d-2$ orthogonal hyperplanes of symmetry & $\lam{k+1}{m,t}\le\lam{k}{m+1,t}$ for all odd $k$. For $d=2$ these are all planar sets, and for $d=3$ one plane of symmetry is required & \cref{thm:mirror}(i)\\
Sets in $\R^3$ with a symmetry that reverses the orientation & $\lam{k+1}{m,t}\le\lam{k}{m+1,t}$ for all odd $k$ & \cref{thm:mirror}(ii)\\
Bodies of revolution & $\lam{k+1}{m,t}\le\lam{k}{m+1,t}$ unless every angular degree occurs an even number of times among the first $k$ eigenfunctions of order $(m+1,t)$ & \cref{prop:revolution}\\
Symmetry $g\in O(d)$ that fixes only the origin & $\lam{k+1}{m,t}\le\lam{k}{m+1,t}$ unless $g$ has trace $0$ on the span of the first $k$ eigenfunctions of order $(m+1,t)$ & \cref{thm:trace}\\
Centrally symmetric sets & $\lam{k+1}{m,t}\le\lam{k}{m+1,t}$ for all odd $k$, in every dimension & \cref{cor:p}\\
Order $p^a$, only the origin fixed & $\lam{k+1}{m,t}\le\lam{k}{m+1,t}$ for all $k$ not divisible by $p$ & \cref{cor:p}\\
Weighted circle, no zero weight & $\lam{k+2}{m,t}\le\lam{k}{m+1,t}$ for all $k$ & \cref{thm:circular}\\
$O(d)$-invariant sets & $\lam{k+d}{m,t}\le\lam{k}{m+1,t}$ for all $k$ when $d\ge2$ & \cref{thm:circular}\\
Balls & The shift $d$ is optimal in dimension at least two. For $d=1$ equality for odd $k$ and failure for even $k$ & \cref{thm:payne}\\
Order increment $r$ on a ball, $d\ge2$ & Optimal shift at the first new eigenvalue, asymptotic to $(2\pi)^{-d}\omega_d^2 r^d$ for integral $t$ & \cref{opt}\\
Spectrum of a ball & $\biguplus_{\ell}h_{d,\ell}\,S_t(d+2(m-t)+2\ell)$, where $S_t(N)$ is the radial Dirichlet spectrum of $(-\Delta)^t$ on $B^N$ & \cref{thm:shift}\\
First eigenvalue of a ball & Simple, equal to $\lam{1}{t,t}(B^{d+2(m-t)})$, with a positive radially decreasing eigenfunction & \cref{thm:first}\\
Interlacing & $\mu_k(N)<\mu_k(N')<\mu_{k+1}(N)$ for the elements $\mu_k$ of $S_t(N)$, all real $t>0$ and $1\le N<N'\le N+4$ & \cref{thm:interlace}\\
Large order & Asymptotics with relative error $O(1/m)$ of every fixed eigenvalue of a ball as $m\to\infty$ with $m-t$ fixed & \cref{thm:large}\\
\bottomrule
\end{tabular}
\medskip
\caption{Main results. Here $h_{d,\ell}$ is the dimension of the space of spherical harmonics of degree $\ell$ in $d$ variables. \Cref{sec:payne-balls,sec:bessel} contain further results for balls: larger increments of the order, an identity with the equatorial ball, enclosures by zeros of Bessel functions, and shifts that grow with $k$.}
\label{tab:results}
\end{table}

\section{Introduction}

\subsection{Payne's conjecture}
Let $\Omega\subset\R^d$ be an open set of finite measure. The eigenvalues of the fixed membrane and of the buckling problem for the clamped plate,
\begin{equation}\label{eq:two}
-\Delta u=\lambda u,\quad u\in H^1_0(\Omega),\qquad\qquad \Delta^2u=-\Lambda\,\Delta u,\quad u\in H^2_0(\Omega),
\end{equation}
form sequences $0<\lambda_1(\Omega)\le\lambda_2(\Omega)\le\cdots$ and $0<\Lambda_1(\Omega)\le\Lambda_2(\Omega)\le\cdots$, repeated according to multiplicity. Payne \cite{Pay55} proved $\lambda_2(\Omega)\le\Lambda_1(\Omega)$, where a gap in his argument was filled by Friedlander \cite{Fri04}, and conjectured
\begin{equation}\label{eq:payne}
\lambda_{k+1}(\Omega)\ \le\ \Lambda_k(\Omega)\qquad(k\ge1).
\end{equation}
Both problems belong to the family
\begin{equation}\label{eq:problem}
(-\Delta)^m u=\lambda\,(-\Delta)^{m-t}u\quad\text{in }\Omega,\qquad u\in H^m_0(\Omega),\qquad 1\le t\le m,
\end{equation}
with eigenvalues $0<\lam{1}{m,t}(\Omega)\le\lam{2}{m,t}(\Omega)\le\cdots\to\infty$.
The pair $(1,1)$ is the Dirichlet Laplacian, $(2,1)$ is the buckling problem, and $(m,m)$ is the
Dirichlet problem for the polyharmonic operator $(-\Delta)^m$. Buoso and Freitas \cite{BF25} proved $\lam{2}{m,t}(\Omega)\le\lam{1}{m+1,t}(\Omega)$ and formulated the conjecture
\begin{equation}\label{eq:conj}
\lam{k+1}{m,t}(\Omega)\ \le\ \lam{k}{m+1,t}(\Omega)\qquad(k\ge1),
\end{equation}
which they call the generalised Payne buckling inequality.

Levitin and Polterovich \cite{LP26} recently proved \eqref{eq:payne} for bounded planar open sets and all odd $k$, and they point out that their trial functions have no direct analogue in dimension $d\ge3$. In dimension one \eqref{eq:payne} fails for even $k$ \cite{BLPS21}, and it fails on flat cylinders and on hemispheres \cite{BL26}. For $m=t=1$, proofs for planar convex sets and $k=2,4$, and for planar ellipses and concentric shells and all $k$, are announced in \cite{WP26}.

\subsection{Symmetric domains}

\begin{theorem}[Hyperplanes of symmetry]\label{thm:mirror}
Let $1\le t\le m$. Then \eqref{eq:conj} holds for all odd $k$ in the following cases.
\begin{enumerate}
\item $\Omega\subset\R^d$, $d\ge2$, is an open set of finite measure that is symmetric with respect to $d-2$ pairwise orthogonal hyperplanes.
\item $\Omega\subset\R^3$ is an open set of finite measure that is invariant under an isometry of $\R^3$ that reverses the orientation.
\end{enumerate}
\end{theorem}

For $d=2$ no symmetry is required in part (i). For bounded sets and $m=t=1$ this is the theorem of Levitin and Polterovich. Their skew-symmetric pairing is the starting point of the reflection argument below. In $\R^3$ one plane of symmetry is enough. This includes the prisms $\omega\times(-a,a)$ over arbitrary planar sets $\omega$ and all bodies of revolution, and for the latter we also obtain a result for even $k$ (\cref{prop:revolution}). In $\R^d$ part (i) includes the products of a planar set and $d-2$ intervals. Part (ii) shows that a set in $\R^3$ for which \eqref{eq:conj} fails for some odd $k$ is not congruent to its mirror image.

The next result applies in every dimension. We say that $\Omega$ is invariant under $g\in O(d)$ if $g\Omega=\Omega$. Then $g$ acts on functions by $(gu)(x)=u(g^{-1}x)$ and maps eigenfunctions to eigenfunctions.

\begin{theorem}[Symmetry criterion]\label{thm:trace}
Let $\Omega\subset\R^d$ be an open set of finite measure that is invariant under some $g\in O(d)$ with $\det(1-g)\ne0$. Let $1\le t\le m$ and $k\ge1$. If
\[
\lam{k+1}{m,t}(\Omega)\ >\ \lam{k}{m+1,t}(\Omega),
\]
then $g$ maps the span $U_k$ of the first $k$ eigenfunctions of order $(m+1,t)$ onto itself, and $\Tr(g|_{U_k})=0$.
\end{theorem}

The condition $\det(1-g)\neq0$ means that $g$ fixes only the origin. For $g=-1$ the trace is the number of even eigenfunctions minus the number of odd eigenfunctions among the first $k$, and it is nonzero when $k$ is odd.

\begin{corollary}\label{cor:p}
Let $\Omega\subset\R^d$ be an open set of finite measure and let $1\le t\le m$.
\begin{enumerate}
\item If $\Omega$ is centrally symmetric, then \eqref{eq:conj} holds for every odd $k$. In particular $\lambda_{k+1}(\Omega)\le\Lambda_k(\Omega)$ for every odd $k$, in every dimension.
\item If $\Omega$ is invariant under some $g\in O(d)$ with $\det(1-g)\ne0$ whose order is a power of a prime $p$, then \eqref{eq:conj} holds for every $k$ that is not divisible by $p$.
\item If $\Omega$ is invariant under a finite group of $n$ elements of $O(d)$, each of which except $1$ fixes only the origin, then \eqref{eq:conj} holds for every $k$ that is not divisible by $n$.
\end{enumerate}
\end{corollary}

Part (i) applies to boxes, ellipsoids and all other centrally symmetric convex bodies. For $d=2$ and $d=3$ it is contained in \cref{thm:mirror}. Part (iii) applies to planar sets with $n$-fold rotational symmetry. Together with \cref{thm:mirror} it proves \eqref{eq:conj} for such sets and all $k$ that are not divisible by $\lcm(2,n)$; see \cref{fig:indices}. For an interval the criterion of \cref{thm:trace} is sharp: with $g=-1$ the trace vanishes for all even $k$, and these are the $k$ for which \eqref{eq:conj} fails, see \cref{thm:payne}.

A circle of symmetries with no nonzero common fixed vector gives a comparison at every index. In suitable orthogonal coordinates this action is
\[
 R_\theta(z_1,\ldots,z_q)=(e^{iw_1\theta}z_1,\ldots,e^{iw_q\theta}z_q)
 \quad (w_a\in\mathbb N,\ w_a>0).
\]
Indeed the complex characters of a circle occur in conjugate pairs in a real orthogonal representation, and one can orient each plane separately. We call $\Omega\subset\C^q=\R^{2q}$ circular if $e^{i\theta}\Omega=\Omega$ for all $\theta\in\R$.

\begin{theorem}[Circular and radial sets]\label{thm:circular}
Let $1\le t\le m$ and $k\ge1$.
\begin{enumerate}
\item If $\Omega\subset\C^q$ is an open set of finite measure invariant under all $R_\theta$, then $\lam{k+2}{m,t}(\Omega)\le\lam{k}{m+1,t}(\Omega)$.
\item If $d\ge2$ and $\Omega\subset\R^d$ is an open set of finite measure that is invariant under $O(d)$, then $\lam{k+d}{m,t}(\Omega)\le\lam{k}{m+1,t}(\Omega)$.
\end{enumerate}
\end{theorem}

Part (i) contains polydiscs, the ellipsoids $\sum a_j\abs{z_j}^2<1$ and all Reinhardt domains. Part (ii) contains balls and spherical shells. By \cref{thm:payne} the shift $d$ in part (ii) is the largest possible for balls, and for $q=1$ the same is true of the shift $2$ in part (i).

\begin{figure}[t]
\centering
\includegraphics[width=.97\textwidth]{indices.pdf}
\caption{The indices $k\le24$ for which $\lambda_{k+1}(\Omega)\le\Lambda_k(\Omega)$, and more generally \eqref{eq:conj}, is proved. The case $k=1$ is due to Payne \cite{Pay55} and Friedlander \cite{Fri04}, for all orders to Buoso and Freitas \cite{BF25}. The case of odd $k$ in the plane is due to Levitin and Polterovich \cite{LP26} for $m=t=1$. The other filled dots are \cref{thm:mirror,cor:p,thm:circular}.}
\label{fig:indices}
\end{figure}

\subsection{The Dirac operator}
Let $\Lambda=\lam{k}{m+1,t}(\Omega)$. An eigenfunction $u$ of order $(m+1,t)$ with eigenvalue at most $\Lambda$ provides trial functions for the order $(m,t)$ in two ways: $u$ itself, and its first derivatives. A single derivative $\partial_ju$ can have a large Rayleigh quotient. The Dirac operator
\[
D=\sum_{j=1}^d\gamma_j\,\partial_j,\qquad \gamma_i\gamma_j+\gamma_j\gamma_i=2\delta_{ij},
\]
with Hermitian matrices $\gamma_j$, combines all derivatives. Since $\bigl(\sum\gamma_j\xi_j\bigr)^2=\abs\xi^2$, it satisfies $\int\abs\xi^{2s}\abs{\widehat{Du}}^2=\int\abs\xi^{2s+2}\abs{\hat u}^2$ for all $s$, so the Rayleigh quotient of order $(m,t)$ at $Du$ equals the Rayleigh quotient of order $(m+1,t)$ at $u$. In this way $U_k$ and $D(U_k\otimes\C^r)$ are two spaces of trial functions, and a symmetry $g$ with $\det(1-g)\ne0$ acts on them with opposite signs. If \eqref{eq:conj} fails, then both spaces are isomorphic, as representations, to the space of eigenfunctions of order $(m,t)$ up to $\Lambda$, and the trace of $g$ has to vanish.

For $g=-1$ the argument is a count of even and odd functions. Let $k_\pm$ be the numbers of even and odd functions among the first $k$ eigenfunctions of order $(m+1,t)$, and let $N_\pm$ be the numbers of even and odd eigenfunctions of order $(m,t)$ with eigenvalue at most $\Lambda$. Differentiation exchanges even and odd functions, so
\begin{equation}\label{eq:parity}
N_+\ge\max\{k_+,k_-\},\qquad N_-\ge\max\{k_+,k_-\},\qquad N_++N_-\ \ge\ k+\abs{k_+-k_-}.
\end{equation}
See \cref{fig:modes}.

For \cref{thm:mirror} we use the form $q=a_m-\Lambda\,a_{m-t}$, where $a_s$ belongs to $(-\Delta)^s$. If \eqref{eq:conj} fails, then the bilinear form $\operatorname{Re}q(Du,w)$ on $U_k\otimes\C^r$ is nondegenerate (\cref{lem:form}). It is skew-symmetric, because derivatives are. In the plane it comes from a complex skew-symmetric matrix of size $k$, which is singular when $k$ is odd, and hyperplanes of symmetry reduce the general case to this one. In $\R^3$ the form comes from a Hermitian matrix of size $2k$. All its eigenvalues have even multiplicity, and a symmetry that reverses the orientation exchanges the positive and the negative ones. So there are $k$ positive eigenvalues, and $k$ is even.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{modes.pdf}
\caption{Payne's conjecture for a parallelogram and $k=5$. Three of the first five buckling modes are even and two are odd. The modes $u$ and their images $Du$ under the Dirac operator are trial functions for the membrane, and $D$ exchanges even and odd functions. Hence at least three even and at least three odd membrane modes have eigenvalues $\lambda_j\le\Lambda_5$, and $\lambda_6\le\Lambda_5$. The lower row illustrates the counts five and four from a Rayleigh--Ritz calculation. The generators $(1,0)$ and $(0.30,0.65)$ with parameters in $[-1,1]$ give these counts at polynomial degrees seven and nine.}
\label{fig:modes}
\end{figure}

\subsection{Balls}
Let $B^n$ be the unit ball of $\R^n$. All results hold for balls of any radius, because both sides of \eqref{eq:conj} scale by the same factor.

\begin{theorem}[Optimal shift]\label{thm:payne}
Let $1\le t\le m$.
\begin{enumerate}
\item If $d\ge2$, then $\lam{d+1}{m,t}(B^d)=\lam{1}{m+1,t}(B^d)<\lam{d+2}{m,t}(B^d)$. Hence $d$ is the largest shift for which the inequality in \cref{thm:circular}\textup{(ii)} holds for balls and all $k$.
\item If $d=1$, then for every $j\ge1$
\[
\lam{2j}{m,t}(B^1)=\lam{2j-1}{m+1,t}(B^1)\qquad\text{and}\qquad \lam{2j+1}{m,t}(B^1)>\lam{2j}{m+1,t}(B^1).
\]
Hence \eqref{eq:conj} holds with equality for odd $k$ and fails for every even $k$.
\end{enumerate}
\end{theorem}

For balls Buoso and Freitas verified \eqref{eq:conj} when $t\in\{1,2\}$ and related the remaining cases to an interlacing property of the solutions of a determinantal equation in Bessel functions, which they describe as difficult. This interlacing property is contained in \cref{thm:interlace} below.

Let $h_{d,\ell}$ be the dimension of the space of harmonic homogeneous polynomials of degree $\ell$ in $d$ variables, so that
\begin{equation}\label{eq:hgen}
\sum_{\ell\ge0}h_{d,\ell}\,z^\ell=\frac{1+z}{(1-z)^{d-1}} .
\end{equation}
For $N\in\N$ let
$S_t(N)=\{\mu_1(N)\le\mu_2(N)\le\cdots\}$
be the sequence of eigenvalues of $(-\Delta)^tw=\mu w$, $w\in H^t_0(B^N)$, with radial eigenfunctions.
We write $\Spec^{(m,t)}(\Omega)$ for the multiset of eigenvalues of \eqref{eq:problem}, $\uplus$ for the union of multisets and $c\,S$ for the multiset $S$ with all multiplicities multiplied by $c$.

\begin{theorem}[Dimension shift]\label{thm:shift}
For all $d\ge1$ and $1\le t\le m$,
\[
\Spec^{(m,t)}(B^d)=\biguplus_{\ell\ge0}\,h_{d,\ell}\;S_t\bigl(d+2(m-t)+2\ell\bigr).
\]
The multiset $h_{d,\ell}\,S_t(d+2(m-t)+2\ell)$ consists of the eigenvalues whose eigenfunctions have the form $f(\abs x)Y(x)$ with $Y$ a harmonic homogeneous polynomial of degree $\ell$.
\end{theorem}

Raising $m$ by one raises every dimension in \cref{thm:shift} by two, which is the same as replacing $\ell$ by $\ell+1$. The order $2m+2$ therefore has the same radial spectra as the order $2m$ except for the first one, with smaller multiplicities; see \cref{fig:ladder}.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{ladder.pdf}
\caption{The spectrum on $B^3$ splits when the order increases. Left, all eigenvalues $\lambda$ of $\Delta^2u=\lambda u$ on $B^3$ with $\lambda^{1/4}<10$, one dot per eigenfunction, arranged by the degree $\ell$ of the spherical harmonic. The column $\ell$ is the radial spectrum in dimension $N=3+2\ell$, repeated $2\ell+1$ times. The blue dots, moved one column to the left, form the spectrum of $-\Delta^3u=-\lambda\Delta u$ on $B^3$. The orange dots form the spectrum of $(-\Delta)^{5/2}u=\lambda(-\Delta)^{1/2}u$ on the equatorial disc $B^2$. At least three orange dots lie at or below every blue dot by \cref{eq:difference}.}
\label{fig:ladder}
\end{figure}

\begin{theorem}[The lowest eigenvalues]\label{thm:first}
Let $1\le t\le m$ and $N=d+2(m-t)$.
\begin{enumerate}
\item The first eigenvalue $\lam{1}{m,t}(B^d)=\lam{1}{t,t}(B^{N})$ is simple. If $w>0$ is the first eigenfunction of $(-\Delta)^t$ on $B^{N}$ with Dirichlet conditions, then the first eigenfunction of \eqref{eq:problem} on $B^d$ is
\begin{equation}\label{eq:marginal}
u(x)=\int_{\R^{2(m-t)}}w(x,y)\dx y ,
\end{equation}
where $w$ is extended by zero. It is positive and radially decreasing.
\item If $d\ge2$, the second and third distinct eigenvalues are $\lam{1}{t,t}(B^{N+2})$ and $\lam{1}{t,t}(B^{N+4})$, with multiplicities $d$ and $\tfrac12(d-1)(d+2)$.
\end{enumerate}
\end{theorem}

For $t<m$ the simplicity of the first eigenvalue on balls was left open in \cite{BF25}, since the Krein--Rutman theorem does not apply directly to \eqref{eq:problem}. The integral \eqref{eq:marginal} transfers positivity from Boggio's formula in dimension $N$ to the problem of order $2m$ in dimension $d$. The first buckling mode $1+\cos\pi x$ of an interval, for example, is the integral of the first Dirichlet eigenfunction of the three-dimensional ball over plane sections (\cref{fig:marginal}).

\begin{figure}[t]
\centering
\includegraphics[height=8.1cm]{marginal.pdf}
\caption{\Cref{thm:first} for $d=1$, $(m,t)=(2,1)$. Integrating the first Dirichlet eigenfunction of the Laplacian on $B^3$ over plane sections gives a multiple of $1+\cos\pi x$, the first eigenfunction of $u''''=-\lambda u''$ on $(-1,1)$ with $u=u'=0$ at $\pm1$. Both eigenvalues equal $\pi^2$.}
\label{fig:marginal}
\end{figure}

The radial spectra in different dimensions are related as follows. The quantities $\mu_k(N)$ are defined for all real $t>0$ and $N\ge1$ by the variational problem \eqref{eq:PtN} below, which agrees with the definition above when $t$ and $N$ are integers.

\begin{theorem}[Interlacing]\label{thm:interlace}
Let $t>0$ and $N\ge1$ be real. The eigenvalues $\mu_k(N)$ are simple, and
\begin{equation}\label{eq:chain}
\mu_k(N)<\mu_k(N')<\mu_{k+1}(N)\qquad\text{for }N<N'\le N+4,\ k\ge1.
\end{equation}
In particular $\mu_k(N)<\mu_k(N+2)<\mu_k(N+4)<\mu_{k+1}(N)$.
\end{theorem}

For $t=1$ one has $\mu_k(N)=j_{N/2-1,k}^2$, and \eqref{eq:chain} is the classical interlacing $j_{\nu,k}<j_{\nu',k}<j_{\nu,k+1}$ for $\nu<\nu'\le\nu+2$.
For integers $t\ge3$, \cref{thm:shift,thm:interlace} answer the questions of existence and interlacing raised in \cite[Appendix~A]{BF25}: for every $\ell$ the determinantal equation has infinitely many solutions, and the solutions for $\ell$, $\ell+1$ and $\ell+2$ strictly interlace. In particular three consecutive degrees never share an eigenvalue.

Let the difference $m-t$ be fixed and let the order tend to infinity. For the first eigenvalue Buoso and Freitas \cite{BF25} obtained $\lam{1}{m,m}(B^d)^{1/2m}=\frac{2m}e+\frac d{2e}\log m+O(1)$ and $\lam{1}{m,m-q}(B^d)^{1/2(m-q)}=\frac{2m}e+O(\log m)$. The leading term of $\lam{1}{m,m}(B^d)$ itself was found by B\"ottcher and Widom \cite{BW07} for $d=1$ and by Eveson \cite{Eve12} for all $d$.

\begin{theorem}[Large order]\label{thm:large}
Let $d\ge1$ and let $q,\ell,n\ge0$ be fixed integers with $h_{d,\ell}>0$. Put $\beta=\frac d2+q$ and $(\beta)_j=\beta(\beta+1)\cdots(\beta+j-1)$. As $t\to\infty$, the $(n+1)$st eigenvalue of \eqref{eq:problem} on $B^d$ with $m=t+q$ among those of angular degree $\ell$, each counted once, equals
\begin{equation}\label{eq:large}
\Bigl(1+O\bigl(\tfrac1t\bigr)\Bigr)\;\frac{2^{\beta+1}\pi}{\Gamma(\beta)}\;t^\beta\Bigl(\frac{2t}e\Bigr)^{2t}\;\frac{(2t)^{\ell+2n}}{n!\,(\beta)_{\ell+n}} .
\end{equation}
\end{theorem}

For large order the low eigenvalues therefore form groups, indexed by $L=\ell+2n=0,1,2,\dots$, and the eigenvalues in the group $L$ are of size $t^L\lam{1}{m,t}(B^d)$. The group $L$ has $\sum_{\ell+2n=L}h_{d,\ell}=\binom{L+d-1}{d-1}$ members, which is the multiplicity of the $L$th level of the harmonic oscillator in $\R^d$. For $\ell=n=0$, taking roots in \eqref{eq:large} gives
\begin{equation}\label{eq:roots}
\Bigl[\lam{1}{m,m-q}(B^d)\Bigr]^{\frac1{2(m-q)}}=\frac{2m}e+\frac{d+2q}{2e}\log m+\frac1e\Bigl(\log\frac{2^{\beta+1}\pi}{\Gamma(\beta)}-2q\Bigr)+O\Bigl(\frac{\log^2m}m\Bigr).
\end{equation}
\Cref{prop:gamma} contains a product of Gamma functions that approximates each eigenvalue with relative error $O(t^{-2})$.

\subsection{Order of the proofs}
\Cref{sec:counting,sec:symmetric,sec:mirror,sec:circular} contain the proofs for general sets, and the remaining sections are about balls. The results for balls that involve real orders use the quadratic forms of \cref{sec:forms}. The numerical figures illustrate the variational calculation. The file \texttt{check\_spectra.py} gives independent polynomial Rayleigh--Ritz tests, including the parity counts and the finite-dimensional signatures. All spectral comparisons below are analytic.

\section{Counting and trial functions}\label{sec:counting}

For $s\ge0$ and $u\in H^s(\R^n;\C^r)$ let $\hat u(\xi)=(2\pi)^{-n/2}\int_{\R^n}e^{-ix\cdot\xi}u(x)\dx x$ and
\[
a_s(u)=\int_{\R^n}\abs\xi^{2s}\abs{\hat u(\xi)}^2\dx\xi ,
\]
where $\abs\cdot$ is the Euclidean norm of $\C^r$, and let $a_s(\cdot,\cdot)$ be the corresponding sesquilinear form. Functions in $H^m_0(\Omega)$ are extended by zero. For integers $s$ the form $a_s$ belongs to $(-\Delta)^s$, and \eqref{eq:problem} means that
\[
a_m(u,v)=\lambda\,a_{m-t}(u,v)\qquad\text{for all }v\in H^m_0(\Omega).
\]
Since $\Omega$ has finite measure, $a_{m-t}$ is compact relative to $a_m$. Indeed the Fourier restriction to any bounded frequency ball is Hilbert--Schmidt from $L^2(\Omega)$. On a small ball its squared norm is less than $1/2$, giving the bound of $L^2$ by $a_m$. Outside a large ball the lower-order energy is bounded by its radius to the power $-2t$ times $a_m$. Hence there is a sequence of real eigenfunctions $u_j$ with eigenvalues $\lambda_j=\lam{j}{m,t}(\Omega)$ and $a_{m-t}(u_i,u_j)=\delta_{ij}$ such that every $u\in H^m_0(\Omega)$ satisfies
\begin{equation}\label{eq:expansion}
a_m(u)=\sum_j\lambda_j\abs{c_j}^2,\qquad a_{m-t}(u)=\sum_j\abs{c_j}^2,\qquad c_j=a_{m-t}(u,u_j).
\end{equation}

Fix $t$ and $\Lambda>0$. For $m\ge t$ put
\[
Q_m(u)=a_m(u)-\Lambda\,a_{m-t}(u),\qquad E_m=\operatorname{span}\bigl\{u_j:\lam{j}{m,t}(\Omega)\le\Lambda\bigr\},\qquad N_m=\dim E_m .
\]
Let $P_m$ be the projection of $H^m_0(\Omega)$ onto $E_m$ that is orthogonal for $a_{m-t}$. We use the same letters for functions with values in $\C^r$, to which $P_m$ is applied componentwise.

\begin{lemma}[Counting]\label{lem:count}
Let $V\subset H^m_0(\Omega)\otimes\C^r$ be a real linear subspace with $Q_m\le0$ on $V$. Then $P_m$ is injective on $V$. In particular $\dim_{\R}V\le2r\,N_m$, and $\dim_{\C}V\le r\,N_m$ if $V$ is a complex subspace.
\end{lemma}
\begin{proof}
If $v\in V$ and $P_mv=0$, then \eqref{eq:expansion} gives $0\ge Q_m(v)=\sum_{\lambda_j>\Lambda}(\lambda_j-\Lambda)\abs{c_j}^2$, so $v=0$.
\end{proof}

\begin{lemma}[Trial functions]\label{lem:trial}
Let $u\in E_{m+1}\otimes\C^r$, $u\ne0$.
\begin{enumerate}
\item $u\in H^m_0(\Omega)\otimes\C^r$ and $Q_m(u)<0$.
\item Let $T=\sum_jA_j\partial_j$ with matrices $A_j\in\C^{r\times r}$ such that $\sum_jA_j\xi_j$ is $\abs\xi$ times a unitary matrix for every $\xi\in\R^d$. Then $Tu\in H^m_0(\Omega)\otimes\C^r$, $Tu\ne0$ and $Q_m(Tu)=Q_{m+1}(u)\le0$.
\end{enumerate}
\end{lemma}
\begin{proof}
On $E_{m+1}\otimes\C^r$ we have $a_{m+1}\le\Lambda a_{m+1-t}$ by \eqref{eq:expansion}. By H\"older's inequality $s\mapsto\log a_s(u)$ is convex, and it is strictly convex because $\abs\xi$ is not constant on the set $\{\hat u\ne0\}$, which has positive measure. Hence
\[
\frac{a_m(u)}{a_{m-t}(u)}\ <\ \frac{a_{m+1}(u)}{a_{m+1-t}(u)}\ \le\ \Lambda ,
\]
which is (i). In (ii), $\abs{\widehat{Tu}(\xi)}=\abs{\sum_jA_j\xi_j\,\hat u(\xi)}=\abs\xi\abs{\hat u(\xi)}$, so $a_s(Tu)=a_{s+1}(u)$ for $s=m$ and $s=m-t$. The first derivatives of functions in $H^{m+1}_0(\Omega)$ belong to $H^m_0(\Omega)$.
\end{proof}

By (i) and \cref{lem:count}, $N_{m+1}\le N_m$, that is, $\lam{k}{m,t}(\Omega)\le\lam{k}{m+1,t}(\Omega)$ for all $k$.

\section{Symmetric domains}\label{sec:symmetric}

\subsection{Matrices}
Let $r=2^{\lfloor d/2\rfloor}$. There are Hermitian $r\times r$ matrices $\gamma_1,\dots,\gamma_d$ with $\gamma_i\gamma_j+\gamma_j\gamma_i=2\delta_{ij}$, for example products of Pauli matrices \cite[Chapter~I]{LM89}. For $v\in\R^d$ put $\gamma(v)=\sum v_j\gamma_j$. Then $\gamma(v)^2=\abs v^2$, and the Dirac operator $D=\sum\gamma_j\partial_j$ satisfies the assumption on $T$ in \cref{lem:trial}.

\begin{lemma}\label{lem:lift}
Let $g\in O(d)$ and $\det(1-g)\ne0$. There is a unitary $r\times r$ matrix $A$ with
\[
\gamma(gv)\,A=-A\,\gamma(v)\quad(v\in\R^d)\qquad\text{and}\qquad \Tr A\ne0 .
\]
\end{lemma}
\begin{proof}
Since $-g$ does not have the eigenvalue $-1$, there is an orthonormal basis of $\R^d$ in which $-g$ is a sum of rotations by angles $\varphi_i\in(-\pi,\pi)$ in the planes $\langle e_{2i-1},e_{2i}\rangle$, $1\le i\le\lfloor d/2\rfloor$, and of the identity on $\langle e_d\rangle$ if $d$ is odd. Replacing $\gamma_j$ by $\gamma(e_j)$ we may assume that this is the standard basis. The matrix $\gamma_1\gamma_2$ has square $-1$ and anticommutes with $\gamma_1$ and $\gamma_2$, so
\[
\Bigl(\cos\tfrac\varphi2-\sin\tfrac\varphi2\,\gamma_1\gamma_2\Bigr)\gamma_1\Bigl(\cos\tfrac\varphi2+\sin\tfrac\varphi2\,\gamma_1\gamma_2\Bigr)
=(\cos\varphi-\sin\varphi\,\gamma_1\gamma_2)\,\gamma_1=\cos\varphi\,\gamma_1+\sin\varphi\,\gamma_2 ,
\]
and similarly for $\gamma_2$, while the other $\gamma_j$ commute with $\gamma_1\gamma_2$. Hence
\[
A=\prod_i\Bigl(\cos\tfrac{\varphi_i}2-\sin\tfrac{\varphi_i}2\,\gamma_{2i-1}\gamma_{2i}\Bigr)
\]
is unitary and satisfies $A\gamma(v)A^{-1}=\gamma(-gv)$. If the product is expanded, every term except the first contains a product of a positive even number of different $\gamma_j$. Such a product anticommutes with each of its factors and therefore has trace $0$. So $\Tr A=r\prod_i\cos\frac{\varphi_i}2\ne0$.
\end{proof}

\subsection{Proof of the symmetry criterion}

\begin{proof}[Proof of \cref{thm:trace}]
Let $\Lambda=\lam{k}{m+1,t}(\Omega)<\lam{k+1}{m,t}(\Omega)$. Then $N_{m+1}\ge k$ and $N_m\le k$, and \cref{lem:count,lem:trial} give $N_{m+1}\le N_m$. Hence
\[
\dim E_{m+1}=\dim E_m=k .
\]
In particular $E_{m+1}=U_k$ is a sum of eigenspaces, and both spaces are invariant under $g$. We compute the trace of $g$ in two ways.

\smallskip
\emph{The functions $u$.} By \cref{lem:trial}(i) and \cref{lem:count} the projection $P_m:E_{m+1}\to E_m$ is injective, hence bijective, and it commutes with $g$. Therefore
\begin{equation}\label{eq:trace1}
\Tr(g|_{E_m})=\Tr(g|_{E_{m+1}})=:\chi .
\end{equation}

\emph{The functions $Du$.} By \cref{lem:trial}(ii) and \cref{lem:count} the map $P_mD:E_{m+1}\otimes\C^r\to E_m\otimes\C^r$ is injective, hence bijective. For $u\in E_{m+1}$ and $s\in\C^r$ we have $\partial_j(gu)=\sum_lg_{jl}\,g(\partial_lu)$, so with the matrix $A$ of \cref{lem:lift}
\[
D(gu\otimes As)=\sum_lg(\partial_lu)\otimes\gamma(ge_l)As=-\sum_lg(\partial_lu)\otimes A\gamma_ls=-(g\otimes A)\,D(u\otimes s).
\]
Thus $P_mD\,(g\otimes A)=-(g\otimes A)\,P_mD$. Since $P_mD$ is bijective, the traces of $g\otimes A$ on $E_{m+1}\otimes\C^r$ and on $E_m\otimes\C^r$ are opposite:
\begin{equation}\label{eq:trace2}
\Tr(g|_{E_{m+1}})\,\Tr A=-\Tr(g|_{E_m})\,\Tr A .
\end{equation}
By \eqref{eq:trace1} and \eqref{eq:trace2}, $2\chi\Tr A=0$, and $\Tr A\ne0$.
\end{proof}

\begin{proof}[Proof of \cref{cor:p}]
Suppose that \eqref{eq:conj} fails for $k$. In (i) and (ii) let $n$ be the order of $g$ and $\omega=e^{2\pi i/n}$. The trace of $g$ on $U_k$ is a sum of $k$ powers of $\omega$, so it is congruent to $k$ modulo the ideal generated by $1-\omega$ in $\mathbb Z[\omega]$. If $n$ is a power of $p$, the quotient of $\mathbb Z[\omega]$ by this ideal is the field with $p$ elements. The trace vanishes by \cref{thm:trace}, so $p$ divides $k$. Part (i) is the case $g=-1$. In (iii) the trace on $U_k$ vanishes for every element of the group except $1$. Hence the representation of the group on $U_k$ is a multiple of the regular representation, and $n$ divides $k$.
\end{proof}

\begin{corollary}[A trace bound at every threshold]\label{gap}
With the notation of \cref{lem:lift}, for each $\Lambda>0$,
\[
 N_m-N_{m+1}\ \ge\
 \frac{|\Tr A|}{r}\,|\Tr(g|_{E_{m+1}})|
 =2^{-d/2}|\det(1-g)|^{1/2}\,|\Tr(g|_{E_{m+1}})|.
\]
\end{corollary}
\begin{proof}
Take the two injections in the proof above, both acting in spinor dimension $r$. On the first image the trace of $g\otimes A$ is $\Tr(g|_{E_{m+1}})\Tr A$, and on the second it is its negative. Each orthogonal complement has dimension $r(N_m-N_{m+1})$. The trace on each complement has absolute value at most this dimension by unitarity. Subtract the two expressions for the full trace. The rotation blocks in \cref{lem:lift} give the determinant formula, including the last real line in odd dimension.
\end{proof}

For $g=-1$ one can take $A=1$, and the proof shows more. The operator $D$ maps odd functions to even functions and even functions to odd functions. \Cref{lem:count} can be applied in the subspaces of even and of odd functions of $H^m_0(\Omega)$ separately, and this gives \eqref{eq:parity}.

\subsection{The first eigenvalue}
Friedlander \cite{Fri04} showed that $\lambda_3(\Omega)\le\Lambda_1(\Omega)$ for planar sets with fourfold rotational symmetry. In higher dimensions the corresponding condition is that the symmetry group has no invariant subspace.

\begin{proposition}\label{prop:irreducible}
Suppose that the group $\{g\in O(d):g\Omega=\Omega\}$ acts irreducibly on $\R^d$ and that $\lam{1}{m+1,t}(\Omega)$ is a simple eigenvalue. Then $\lam{d+1}{m,t}(\Omega)\le\lam{1}{m+1,t}(\Omega)$.
\end{proposition}
\begin{proof}
Let $\Lambda=\lam{1}{m+1,t}(\Omega)$, let $u$ be a real first eigenfunction, and let $q$ be the sesquilinear form of $Q_m$. Since $gu=\pm u$ for all $g$ in the group, the real symmetric matrix $q(\partial_iu,\partial_ju)$ commutes with the group. By irreducibility it is a multiple of the identity. Its trace is $Q_{m+1}(u)=0$, so it vanishes. Moreover $q(u,\partial_ju)=0$, because integration by parts gives $q(u,\partial_ju)=-q(\partial_ju,u)$ and all functions are real. With \cref{lem:trial}(i) it follows that $Q_m\le0$ on the span of $u,\partial_1u,\dots,\partial_du$. These functions are linearly independent, since a relation $u=\sum c_j\partial_ju$ or $\sum c_j\partial_ju=0$ would force $\hat u=0$ almost everywhere. Apply \cref{lem:count}.
\end{proof}

\section{Hyperplanes of symmetry}\label{sec:mirror}

\subsection{Skew-symmetric forms}\label{sec:nosym}
The two spaces of trial functions also give a condition when $\Omega$ has no symmetry. It is a consequence of the following observation.

\begin{lemma}\label{lem:form}
Let $V$ be a real vector space with a symmetric bilinear form $Q$ such that every subspace on which $Q(v,v)\le0$ has dimension at most $N$. Let $W\subset V$ be a subspace of dimension $N$ on which $Q$ is negative definite, and let $S:W\to V$ be linear and injective with $Q(Su,Su)\le0$ for all $u\in W$. Then the bilinear form $B(u,w)=Q(Su,w)$ on $W$ is nondegenerate.
\end{lemma}
\begin{proof}
Suppose that $0\ne w\in W$ and $B(u,w)=0$ for all $u\in W$. Then $Q(Su+\alpha w,Su+\alpha w)=Q(Su,Su)+\alpha^2Q(w,w)\le0$ for $u\in W$ and $\alpha\in\R$. If $w=Su$ for some $u$, then $Q(w,w)=B(u,w)=0$, which is excluded. So $S(W)\oplus\R w$ has dimension $N+1$, a contradiction.
\end{proof}

Suppose that \eqref{eq:conj} fails for $k$. As in the proof of \cref{thm:trace}, $\dim E_{m+1}=\dim E_m=k$ and $E_{m+1}=U_k$. Let $q$ be the sesquilinear form of $Q_m$. By \cref{lem:count,lem:trial} we can apply \cref{lem:form} to $V=H^m_0(\Omega)\otimes\C^r$, considered as a real vector space with the form $\operatorname{Re}q$, to $W=E_{m+1}\otimes\C^r$, $N=2kr$, and to $S=D$. Integration by parts gives
\begin{equation}\label{eq:parts}
a_s(\partial_ju,v)=-a_s(u,\partial_jv)\qquad\text{for all }s\ge0,\ u,v\in H^{s+1}(\R^d),
\end{equation}
so the form $\operatorname{Re}q(Du,w)$ is skew-symmetric.

\subsection{An operator with reflections}
Let $d\ge2$. For $3\le j\le d$ let $R_ju$ be the function $u$ with $x_j$ replaced by $-x_j$, and put $\Pi_j=R_3R_4\cdots R_j$ and $\Pi=\Pi_d$. If $d=2$, then $\Pi=1$. On complex-valued functions we consider the real-linear operators
\[
X_1u=\partial_1\bar u,\quad X_2u=i\,\partial_2\bar u,\quad X_ju=i\,\partial_j\Pi_ju\ \ (3\le j\le d),\quad S=X_1+\dots+X_d,\quad Yu=i\,\Pi u .
\]

\begin{lemma}\label{lem:reflect}
Let $s\ge0$ and $u,v\in H^{s+1}(\R^d)$. Then
\[
a_s(Su)=a_{s+1}(u),\qquad \operatorname{Re}a_s(Su,v)=-\operatorname{Re}a_s(u,Sv),\qquad SYu=-YSu .
\]
\end{lemma}
\begin{proof}
We use the real bilinear form $\operatorname{Re}a_s$. It is invariant under complex conjugation, multiplication by $i$ and the reflections $R_j$. Conjugation and $R_j$ are symmetric for this form, while $i$ and $\partial_j$ are skew-symmetric. Moreover conjugation anticommutes with $i$, $\partial_j$ anticommutes with $R_j$, and all other pairs of these operators commute. The product $\Pi_j$ contains $R_j$ once, and it contains $R_i$ if and only if $3\le i\le j$. This gives
\[
X_j^{\mathsf T}=-X_j,\qquad X_j^2=\partial_j^2,\qquad X_iX_j=-X_jX_i\ \ (i\ne j),\qquad X_jY=-YX_j .
\]
For example, if $3\le i<j$, then
\[
X_iX_j=-\partial_i\Pi_i\,\partial_j\Pi_j=-\partial_i\partial_j\Pi_i\Pi_j,\qquad X_jX_i=-\partial_j\Pi_j\,\partial_i\Pi_i=\partial_i\partial_j\Pi_i\Pi_j .
\] Hence $S$ is skew-symmetric, $S^2=\Delta$ and $SY=-YS$, and
\[
a_s(Su)=-\operatorname{Re}a_s(u,S^2u)=-\operatorname{Re}a_s(u,\Delta u)=a_{s+1}(u)
\]
for $u\in H^{s+2}(\R^d)$, and by density for $u\in H^{s+1}(\R^d)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:mirror}\textup{(i)}]
Pairwise orthogonal hyperplanes have a common point, so we may assume that they are given by $x_j=0$, $3\le j\le d$. Suppose that \eqref{eq:conj} fails for some $k$. The space $W=E_{m+1}$ is spanned by real functions and is invariant under the reflections, hence under $Y$. Since $\Omega$ is invariant under the reflections, $S$ maps $W$ to $H^m_0(\Omega)$. By \cref{lem:reflect}, $S$ is injective and $Q_m(Su)=Q_{m+1}(u)\le0$ for $u\in W$. We apply \cref{lem:form} to $V=H^m_0(\Omega)$, considered as a real vector space with the form $\operatorname{Re}q$, and $N=2k$. So
\[
B(u,w)=\operatorname{Re}q(Su,w)\qquad(u,w\in W)
\]
is nondegenerate. By \cref{lem:reflect} it is skew-symmetric, and $B(Yu,Yw)=-B(u,w)$, which is the same as $B(Yu,w)=B(u,Yw)$ since $Y^2=-1$. We regard $W$ as a complex vector space of dimension $k$ on which $i$ acts as $Y$. Then
\[
B(u,w)-i\,B(Yu,w)
\]
is a complex bilinear form on $W$. It is skew-symmetric and nondegenerate. Hence $k$ is even.
\end{proof}

For $d=2$ the operator is $Su=(\partial_1+i\partial_2)\bar u$. In this case the proof is a variant of the argument in \cite{LP26}.

\subsection{Three dimensions}

\begin{proof}[Proof of \cref{thm:mirror}\textup{(ii)}]
An isometry of $\R^3$ that reverses the orientation and has no fixed point is the product of a reflection and a translation parallel to the plane of reflection. Its square is a translation, and a nonempty open set that is invariant under a translation has infinite measure. So we may assume that $g\Omega=\Omega$ for some $g\in O(3)$ with $\det g=-1$.

Let $r=2$, let $\gamma_1,\gamma_2,\gamma_3$ be the Pauli matrices and suppose that \eqref{eq:conj} fails for $k$. On $W=E_{m+1}\otimes\C^2$ we consider the form
\[
H(u,w)=i\,q(Du,w).
\]
It is Hermitian by \eqref{eq:parts}, because the $\gamma_j$ are Hermitian. By \cref{lem:form} it is nondegenerate.

\smallskip
\emph{Both indices are even.} Let $\Theta u=i\gamma_2\bar u$. Since $\gamma_2\bar\gamma_j\gamma_2=-\gamma_j$ for $j=1,2,3$, we have $D\Theta=-\Theta D$, and therefore $H(\Theta u,\Theta w)=\overline{H(u,w)}$. Choose the inner product $a_m$ on $W$. The Hermitian operator that represents $H$ commutes with $\Theta$, so its eigenspaces are invariant under $\Theta$. As $\Theta$ is antilinear and $\Theta^2=-1$, a vector $u\ne0$ is never a multiple of $\Theta u$, and every eigenspace has even dimension. Hence $H$ has $2p$ positive and $2p'$ negative eigenvalues with $2p+2p'=2k$.

\smallskip
\emph{Both indices are equal.} Since $-g$ is a rotation, the construction in \cref{lem:lift} gives a unitary matrix $A$ with $\gamma(gv)A=-A\gamma(v)$ for all $v$. As in the proof of \cref{thm:trace}, $D(g\otimes A)=-(g\otimes A)D$. The operator $g\otimes A$ maps $W$ to itself and preserves $q$, so $H\bigl((g\otimes A)u,(g\otimes A)w\bigr)=-H(u,w)$. Therefore $p=p'$ and $k=2p$.
\end{proof}

By \cref{thm:mirror}(ii), a set in $\R^3$ for which \eqref{eq:conj} fails for an odd $k$ is not congruent to its mirror image. \Cref{fig:signature} shows the form $H$ in two numerical examples. For a symmetry-invariant trial space and an orientation-reversing symmetry the pairing is degenerate at odd $k$ by the two index constraints. In the second calculation the two indices differ by two at odd $k$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.68cm,y=1.65cm,font=\small]
\begin{scope}[shift={(0,0)}]
\draw[gray!65](-.35,0)--(7.35,0);
\foreach \j in {0,...,7}{\draw[gray!18,line width=4pt](\j,-1)--(\j,1);\node at (\j,-1.25) {\pgfmathtruncatemacro{\myk}{\j+2}$\myk$};}
\node at (7.75,-1.25) {$k$};
\foreach \j in {-1,0,1}{\node at (-.72,\j) {$\j$};}
\node at (3.5,1.35) {reflection plane};
\fill[linkblue] (0,-1.0000000) circle (1.6pt);
\fill[linkblue] (0,1.0000000) circle (1.6pt);
\fill[linkblue] (1,-1.0000000) circle (1.6pt);
\fill[BurntOrange] (1,-0.0000000) circle (1.6pt);
\fill[linkblue] (1,1.0000000) circle (1.6pt);
\fill[linkblue] (2,-1.0000000) circle (1.6pt);
\fill[linkblue] (2,-0.0458108) circle (1.6pt);
\fill[linkblue] (2,0.0458108) circle (1.6pt);
\fill[linkblue] (2,1.0000000) circle (1.6pt);
\fill[linkblue] (3,-1.0000000) circle (1.6pt);
\fill[linkblue] (3,-0.2961837) circle (1.6pt);
\fill[BurntOrange] (3,0.0000000) circle (1.6pt);
\fill[linkblue] (3,0.2961837) circle (1.6pt);
\fill[linkblue] (3,1.0000000) circle (1.6pt);
\fill[linkblue] (4,-1.0000000) circle (1.6pt);
\fill[linkblue] (4,-0.4451180) circle (1.6pt);
\fill[linkblue] (4,-0.1095261) circle (1.6pt);
\fill[linkblue] (4,0.1095261) circle (1.6pt);
\fill[linkblue] (4,0.4451180) circle (1.6pt);
\fill[linkblue] (4,1.0000000) circle (1.6pt);
\fill[linkblue] (5,-1.0000000) circle (1.6pt);
\fill[linkblue] (5,-0.5012391) circle (1.6pt);
\fill[linkblue] (5,-0.2101646) circle (1.6pt);
\fill[BurntOrange] (5,-0.0000000) circle (1.6pt);
\fill[linkblue] (5,0.2101646) circle (1.6pt);
\fill[linkblue] (5,0.5012391) circle (1.6pt);
\fill[linkblue] (5,1.0000000) circle (1.6pt);
\fill[linkblue] (6,-1.0000000) circle (1.6pt);
\fill[linkblue] (6,-0.5440555) circle (1.6pt);
\fill[linkblue] (6,-0.3257215) circle (1.6pt);
\fill[linkblue] (6,-0.0306639) circle (1.6pt);
\fill[linkblue] (6,0.0306639) circle (1.6pt);
\fill[linkblue] (6,0.3257215) circle (1.6pt);
\fill[linkblue] (6,0.5440555) circle (1.6pt);
\fill[linkblue] (6,1.0000000) circle (1.6pt);
\fill[linkblue] (7,-1.0000000) circle (1.6pt);
\fill[linkblue] (7,-0.5776747) circle (1.6pt);
\fill[linkblue] (7,-0.4408434) circle (1.6pt);
\fill[linkblue] (7,-0.0568872) circle (1.6pt);
\fill[BurntOrange] (7,-0.0000000) circle (1.6pt);
\fill[linkblue] (7,0.0568872) circle (1.6pt);
\fill[linkblue] (7,0.4408434) circle (1.6pt);
\fill[linkblue] (7,0.5776747) circle (1.6pt);
\fill[linkblue] (7,1.0000000) circle (1.6pt);
\end{scope}
\begin{scope}[shift={(10,0)}]
\draw[gray!65](-.35,0)--(7.35,0);
\foreach \j in {0,...,7}{\draw[gray!18,line width=4pt](\j,-1)--(\j,1);\node at (\j,-1.25) {\pgfmathtruncatemacro{\myk}{\j+2}$\myk$};}
\node at (7.75,-1.25) {$k$};
\foreach \j in {-1,0,1}{\node at (-.72,\j) {$\j$};}
\node at (3.5,1.35) {without symmetry};
\fill[linkblue] (0,-1.0000000) circle (1.6pt);
\fill[linkblue] (0,1.0000000) circle (1.6pt);
\fill[linkblue] (1,-1.0000000) circle (1.6pt);
\fill[linkblue] (1,0.0106879) circle (1.6pt);
\fill[linkblue] (1,0.9893121) circle (1.6pt);
\fill[linkblue] (2,-0.9993874) circle (1.6pt);
\fill[linkblue] (2,-0.0789502) circle (1.6pt);
\fill[linkblue] (2,0.0783376) circle (1.6pt);
\fill[linkblue] (2,1.0000000) circle (1.6pt);
\fill[linkblue] (3,-0.9977325) circle (1.6pt);
\fill[linkblue] (3,-0.3155457) circle (1.6pt);
\fill[linkblue] (3,0.0277189) circle (1.6pt);
\fill[linkblue] (3,0.2855594) circle (1.6pt);
\fill[linkblue] (3,1.0000000) circle (1.6pt);
\fill[linkblue] (4,-1.0000000) circle (1.6pt);
\fill[linkblue] (4,-0.4551540) circle (1.6pt);
\fill[linkblue] (4,-0.1147203) circle (1.6pt);
\fill[linkblue] (4,0.1121399) circle (1.6pt);
\fill[linkblue] (4,0.4582510) circle (1.6pt);
\fill[linkblue] (4,0.9994833) circle (1.6pt);
\fill[linkblue] (5,-1.0000000) circle (1.6pt);
\fill[linkblue] (5,-0.5161093) circle (1.6pt);
\fill[linkblue] (5,-0.2073944) circle (1.6pt);
\fill[linkblue] (5,-0.0216567) circle (1.6pt);
\fill[linkblue] (5,0.2267974) circle (1.6pt);
\fill[linkblue] (5,0.5211091) circle (1.6pt);
\fill[linkblue] (5,0.9972538) circle (1.6pt);
\fill[linkblue] (6,-0.9998989) circle (1.6pt);
\fill[linkblue] (6,-0.5616914) circle (1.6pt);
\fill[linkblue] (6,-0.3146283) circle (1.6pt);
\fill[linkblue] (6,-0.0434881) circle (1.6pt);
\fill[linkblue] (6,0.0495479) circle (1.6pt);
\fill[linkblue] (6,0.3118815) circle (1.6pt);
\fill[linkblue] (6,0.5582774) circle (1.6pt);
\fill[linkblue] (6,1.0000000) circle (1.6pt);
\fill[linkblue] (7,-1.0000000) circle (1.6pt);
\fill[linkblue] (7,-0.5818860) circle (1.6pt);
\fill[linkblue] (7,-0.4318361) circle (1.6pt);
\fill[linkblue] (7,-0.0689768) circle (1.6pt);
\fill[linkblue] (7,0.0014717) circle (1.6pt);
\fill[linkblue] (7,0.0724856) circle (1.6pt);
\fill[linkblue] (7,0.4242349) circle (1.6pt);
\fill[linkblue] (7,0.5846005) circle (1.6pt);
\fill[linkblue] (7,0.9999064) circle (1.6pt);
\end{scope}
\end{tikzpicture}
\caption{The form $H$ on the first $k$ Ritz modes of two tetrahedra, for $m=t=1$ and $\Lambda=\Lambda_k$. The dots are its eigenvalues with respect to the inner product $a_1$, divided by the largest absolute value. Every dot is a double eigenvalue. Left, a tetrahedron with a plane of symmetry. The positive and negative eigenvalues are equally many, so for odd $k$ there is a double eigenvalue $0$ (orange), and $\lambda_{k+1}\le\Lambda_k$. Right, a tetrahedron without symmetry. The vertices are $0$, $(.95,\pm.56,0)$ and $(.34,b,.87)$, with $b=0$ and $.23$. The trial functions are polynomials of degree at most five times the square of the product of the barycentric coordinates.}
\label{fig:signature}
\end{figure}

\subsection{Bodies of revolution}
For bodies of revolution the argument can be applied to each angular mode, and it gives information for even $k$ as well. Let $\Omega\subset\R^3$ be invariant under the rotations $\varrho_\theta$ about the $x_3$-axis. We say that $u$ has angular degree $\ell\in\mathbb Z$ if $u(\varrho_\theta x)=e^{i\ell\theta}u(x)$ for all $\theta$.

\begin{proposition}\label{prop:revolution}
Let $\Omega\subset\R^3$ be an open set of finite measure that is invariant under the rotations about an axis, and suppose that \eqref{eq:conj} fails for $k$. For every $\ell\ge0$ the subspace of $U_k$ of angular degree $\ell$ has even dimension.
\end{proposition}
\begin{proof}
For $\ell\in\mathbb Z$ let $k_\ell$ and $N_\ell$ be the dimensions of the subspaces of functions of angular degree $\ell$ in $E_{m+1}$ and $E_m$. By \cref{lem:count,lem:trial} for functions of a fixed degree, $N_\ell\ge k_\ell$, and $\sum_\ell N_\ell=\sum_\ell k_\ell=k$ shows that $N_\ell=k_\ell$. A function of degree $\ell$ has the form $f(\varrho,x_3)e^{i\ell\varphi}$ in cylindrical coordinates. We call it real if $f$ is real, and write $V_\ell$ for the real vector space of these functions in $H^m_0(\Omega)$. Since $\Omega$ is a union of circles, it is invariant under the reflection $R$ in the plane $x_2=0$. The map $u\mapsto\overline{Ru}$ replaces $f$ by $\bar f$ and preserves $E_{m+1}$ and $E_m$, so the real functions of degree $\ell$ in these spaces form real vector spaces of dimension $k_\ell$ and $N_\ell$. The operators $\partial_3$, $T=\partial_1+i\partial_2$ and $\overline T=\partial_1-i\partial_2$ map real functions of degree $\ell$ to real functions of degree $\ell$, $\ell+1$ and $\ell-1$.

Fix $\ell\ge0$. Let $V=V_\ell\oplus V_{\ell+1}$, let $W\subset V$ be the subspace of pairs of functions in $E_{m+1}$, and let
\[
S(f,g)=\bigl(\partial_3f+\overline Tg,\ Tf-\partial_3g\bigr).
\]
This is the Dirac operator for the Pauli matrices, so $a_s(S(f,g))=a_{s+1}(f)+a_{s+1}(g)$. On $V$ the form $q$ is real, and \eqref{eq:parts} gives $q(\overline Tg,f)=-q(g,Tf)$. Hence $B(u,w)=q(Su,w)$ is skew-symmetric on $W$. By \cref{lem:form} with $N=N_\ell+N_{\ell+1}=\dim W$ it is nondegenerate, so $k_\ell+k_{\ell+1}$ is even. This holds for all $\ell\ge0$, and $k_\ell=0$ for large $\ell$. So every $k_\ell$ is even.
\end{proof}

For a body of revolution \eqref{eq:conj} therefore holds for every $k$ for which some angular degree occurs an odd number of times in $U_k$. For example, $\lambda_3(\Omega)\le\Lambda_2(\Omega)$ holds if the first two buckling modes are not both axially symmetric.

\section{Circular and radial sets}\label{sec:circular}

\begin{proof}[Proof of \cref{thm:circular}\textup{(i)}]
Let $\Lambda=\lam{k}{m+1,t}(\Omega)$. The circle acts on $E_{m+1}$ and on $E_m$. For $j\in\mathbb Z$ let $E_{m+1}^j$ and $E_m^j$ be the subspaces of functions with $u(R_\theta z)=e^{ij\theta}u(z)$. Complex conjugation exchanges $j$ and $-j$. \Cref{lem:count} holds in each of the spaces $\{u\in H^m_0(\Omega):u(R_\theta z)=e^{ij\theta}u(z)\}$, so $\dim E^j_m\ge\dim E^j_{m+1}$ by \cref{lem:trial}(i).

Let $J\ge0$ be the largest $j$ with $E_{m+1}^j\ne0$ and let $0\ne u\in E_{m+1}^J$. The derivatives $\bar\partial_au=\frac12(\partial_{2a-1}+i\partial_{2a})u$, $1\le a\le q$, satisfy $(\bar\partial_au)(R_\theta z)=e^{i(J+w_a)\theta}\bar\partial_au(z)$ and
\[
\sum_{a=1}^qQ_m(\bar\partial_au)=\tfrac14\,Q_{m+1}(u)\ \le\ 0 ,
\]
because $\sum_a\frac14\abs{\xi_{2a-1}+i\xi_{2a}}^2=\frac14\abs\xi^2$. Hence $Q_m(\bar\partial_au)\le0$ for some $a$, and $\bar\partial_au\ne0$. So $E^{J+w_a}_m\ne0$, and by conjugation $E_m^{-J-w_a}\neq0$. Together
\[
N_m\ \ge\ \sum_{\abs j\le J}\dim E^j_{m+1}+2=N_{m+1}+2\ \ge\ k+2 . \qedhere
\]
\end{proof}

\begin{proof}[Proof of \cref{thm:circular}\textup{(ii)}]
Let $\Lambda=\lam{k}{m+1,t}(\Omega)$. The space $H^m_0(\Omega)$ is the orthogonal sum, for $a_m$ and $a_{m-t}$, of the spaces of functions $f(\abs x)Y(x)$, where $Y$ runs through an orthogonal basis of the harmonic homogeneous polynomials of each degree $\ell$. Let $n_\ell^{(m)}$ be the number of eigenvalues at most $\Lambda$ in one of these spaces. It depends only on $\ell$, and $N_m=\sum_\ell h_{d,\ell}\,n^{(m)}_\ell$. By \cref{lem:trial}(i), $n^{(m)}_\ell\ge n^{(m+1)}_\ell$.

We choose $Y(x)=(x_1+ix_2)^\ell$ and $T=\partial_1+i\partial_2$. Since $TY=0$,
\begin{equation}\label{eq:raise}
T\bigl(f(\abs x)\,(x_1+ix_2)^\ell\bigr)=\frac{f'(\abs x)}{\abs x}\,(x_1+ix_2)^{\ell+1}.
\end{equation}
The Fourier transform of $u=f(\abs x)(x_1+ix_2)^\ell$ has the form $G(\abs\xi)(\xi_1+i\xi_2)^\ell$. Integration over spheres gives $a_s(Tu)=c_\ell\,a_{s+1}(u)$ for all $s$, where $c_\ell>0$ is the quotient of the integrals of $\abs{\xi_1+i\xi_2}^{2\ell+2}$ and $\abs{\xi_1+i\xi_2}^{2\ell}$ over the unit sphere. Hence $Q_m(Tu)=c_\ell\,Q_{m+1}(u)$, and \cref{lem:count} yields
\begin{equation}\label{eq:raise-count}
n^{(m)}_{\ell+1}\ \ge\ n^{(m+1)}_\ell\qquad(\ell\ge0).
\end{equation}
Let $L$ be the largest degree with $n^{(m+1)}_L\ge1$. Then
\[
N_m\ \ge\ \sum_{\ell\le L}h_{d,\ell}\,n^{(m+1)}_\ell+h_{d,L+1}=N_{m+1}+h_{d,L+1}\ \ge\ k+d ,
\]
because $h_{d,\ell}\ge d$ for $\ell\ge1$ and $d\ge2$.
\end{proof}

For balls \eqref{eq:raise-count} is an equality by \cref{thm:shift}: the eigenvalues of order $(m,t)$ and degree $\ell+1$ are those of order $(m+1,t)$ and degree $\ell$.

All statements of \cref{sec:counting,sec:symmetric,sec:mirror,sec:circular} remain true for real orders $m\ge t>0$ if $H^m_0(\Omega)$ is replaced by the closure of $C_c^\infty(\Omega)$ in $H^m(\R^d)$. The proofs use only that $\abs\xi^{2m}$ is multiplied by $\abs\xi^2$ when $m$ increases by one.

\section{Radial Fourier transforms}\label{sec:forms}

\subsection{Real orders}
For $s\ge0$ let $\HH^{s}(B^n)=\{u\in H^s(\R^n):\ u=0\text{ a.e.\ outside }B^n\}$.
For integers $s$ we have $\HH^s(B^n)=H^s_0(B^n)$ after extension by zero. For real $p\ge t>0$ and $q=p-t$ let $\Spec^{(p,t)}(B^n)$ be the sequence of eigenvalues of
\begin{equation}\label{eq:weak}
a_p(u,v)=\lambda\,a_q(u,v)\qquad\text{for all }v\in\HH^p(B^n).
\end{equation}
The form $a_p$ is an equivalent squared norm on $\HH^p(B^n)$, and $a_q$ is positive definite and compact relative to it. Hence the eigenvalues form a sequence tending to infinity and
\begin{equation}\label{eq:minmax}
\lam{k}{p,t}(B^n)=\min_{\dim V=k}\ \max_{0\ne u\in V}\frac{a_p(u)}{a_q(u)},\qquad V\subset\HH^p(B^n).
\end{equation}
For integers $p=m$ this is problem \eqref{eq:problem}.

\subsection{Spherical harmonics}
Let $Y$ be a harmonic homogeneous polynomial of degree $\ell$ on $\R^n$ and let $u(x)=f(\abs x)Y(x)$. By the Bochner--Hecke formula \cite[Theorem~IV.3.10]{SW71},
\begin{equation}\label{eq:bochner}
\hat u(\xi)=(-i)^\ell\,Y(\xi)\,G(\abs\xi),
\end{equation}
where $G$ is the radial profile of the Fourier transform of $f(\abs\cdot)$ on $\R^{n+2\ell}$. With $c_Y=\int_{\Sph^{n-1}}\abs Y^2$ this gives
\begin{equation}\label{eq:forms-rad}
a_s(u)=c_Y\int_0^\infty\rho^{2s+n+2\ell-1}\abs{G(\rho)}^2\dx\rho .
\end{equation}

The profiles $G$ are described by the Paley--Wiener theorem. Let $\E$ be the space of even entire functions of exponential type at most $1$.

\begin{lemma}\label{lem:pw}
Let $n\in\N$, $\ell\ge0$ and $p\ge0$. The map $f\mapsto G$ is a bijection from the radial profiles with $f(\abs x)Y(x)\in\HH^p(B^n)$ onto
\[
\Bigl\{G\in\E:\ \int_0^\infty(1+\rho^{2p})\,\rho^{n+2\ell-1}\abs{G(\rho)}^2\dx\rho<\infty\Bigr\}.
\]
\end{lemma}
\begin{proof}
By \eqref{eq:forms-rad} the integral condition is equivalent to $u\in H^p(\R^n)$, and $u$ vanishes outside $B^n$ if and only if $f(\abs\cdot)$ vanishes outside the unit ball of $\R^{n'}$, $n'=n+2\ell$. If this holds, the Fourier transform of $f(\abs\cdot)$ on $\R^{n'}$ extends to an entire function on $\C^{n'}$ bounded by a multiple of $e^{\abs{\operatorname{Im}\zeta}}$. Its restriction to a complex line through a unit vector is $G$, which is therefore entire, even and of type at most $1$.

Conversely let $G\in\E$ satisfy the integral condition. Since $G$ is even, $F(\zeta)=G(\sqrt{\zeta\cdot\zeta})$ is a well-defined entire function on $\C^{n'}$ whose restriction to $\R^{n'}$ is square integrable. Write $\zeta=\xi+i\eta$ and let $\kappa_1\ge\kappa_2\ge0$ be the eigenvalues of the Gram matrix of $\xi$ and $\eta$. Then
\[
\sup_{\abs x\le1}\abs{x\cdot\zeta}^2=\kappa_1,\qquad
\abs{\zeta\cdot\zeta}^2=(\abs\xi^2-\abs\eta^2)^2+4(\xi\cdot\eta)^2=(\kappa_1-\kappa_2)^2 ,
\]
so $\abs{\sqrt{\zeta\cdot\zeta}}\le\sup_{\abs x\le1}\abs{x\cdot\zeta}$. Hence $\abs{F(\zeta)}\le C_\varepsilon\exp\bigl((1+\varepsilon)\sup_{\abs x\le1}\abs{x\cdot\zeta}\bigr)$ for every $\varepsilon>0$, and the Paley--Wiener theorem for convex bodies \cite[Theorem~III.4.9]{SW71} shows that $F|_{\R^{n'}}$ is the Fourier transform of a function supported in the closed unit ball. This function is radial because $F$ is.
\end{proof}

\subsection{The one-dimensional problem}
For real $t>0$ and $N\ge1$ let
\[
\E_N=\Bigl\{G\in\E:\int_0^\infty(1+\rho^{2t})\rho^{N-1}\abs G^2\dx\rho<\infty\Bigr\},
\]
and let $\mu_1(N)\le\mu_2(N)\le\cdots$ be the eigenvalues of the quotient
\begin{equation}\label{eq:PtN}
\frac{\displaystyle\int_0^\infty\rho^{2t}\,\rho^{N-1}\abs{G(\rho)}^2\dx\rho}{\displaystyle\int_0^\infty\rho^{N-1}\abs{G(\rho)}^2\dx\rho},\qquad 0\ne G\in\E_N .
\end{equation}
We write $S_t(N)$ for this sequence.

\begin{proposition}\label{prop:sector}
Let $p\ge t>0$ be real, $n\in\N$ and $\ell\ge0$ with $h_{n,\ell}>0$. The eigenvalues of \eqref{eq:weak} on $B^n$ with eigenfunctions $f(\abs x)Y(x)$, $\deg Y=\ell$, are the elements of $S_t(N)$ with
\[
N=n+2\ell+2(p-t),
\]
each with multiplicity $h_{n,\ell}$ times its multiplicity in $S_t(N)$. In particular
\begin{equation}\label{eq:shift-real}
\Spec^{(p,t)}(B^n)=\biguplus_{\ell\ge0}h_{n,\ell}\,S_t\bigl(n+2(p-t)+2\ell\bigr).
\end{equation}
\end{proposition}
\begin{proof}
Let $q=p-t$ and $u=f(\abs x)Y(x)$. By \eqref{eq:forms-rad} the weights of $a_p$ and $a_q$ are $\rho^{2p+n+2\ell-1}=\rho^{2t}\rho^{N-1}$ and $\rho^{2q+n+2\ell-1}=\rho^{N-1}$, so $a_p(u)/a_q(u)$ is the quotient \eqref{eq:PtN}. The admissible $G$ are given by \cref{lem:pw}. For $G\in\E$ the condition $\int(1+\rho^{2p})\rho^{n+2\ell-1}\abs G^2<\infty$ is equivalent to $\int(1+\rho^{2t})\rho^{N-1}\abs G^2<\infty$, because $G$ is bounded near $0$ and the two weights are comparable on $[1,\infty)$. Hence $G$ ranges over $\E_N$.

The space $\HH^p(B^n)$ is the orthogonal sum, for $a_p$ and for $a_q$, of the closed subspaces spanned by the functions $f(\abs x)Y_i(x)$, where $Y_i$ runs through a basis of the harmonic polynomials that is orthogonal on the sphere. This proves \eqref{eq:shift-real}.
\end{proof}

Taking $n=1$, $\ell=0$ and $p=t+\tfrac{N-1}2$ in \cref{prop:sector} shows that \eqref{eq:PtN} has discrete spectrum and satisfies the min--max principle for every real $N\ge1$. When $N$ is an integer, the choice $n=N$, $\ell=0$, $p=t$ identifies $S_t(N)$ with the radial spectrum of $(-\Delta)^t$ on $B^N$. With $p=m$ and $n=d$, equation \eqref{eq:shift-real} is \cref{thm:shift}.

\section{The first eigenfunction as an integral}\label{sec:marginal}

\begin{proposition}\label{prop:marginal}
Let $1\le t\le m$ be integers and $q=m-t$. Let $w\in H^t_0(B^{d+2q})$ be a radial eigenfunction of $(-\Delta)^t$ with eigenvalue $\mu$. Then $u(x)=\int_{\R^{2q}}w(x,y)\dx y$ is a radial eigenfunction of \eqref{eq:problem} on $B^d$ with eigenvalue $\mu$.
\end{proposition}
\begin{proof}
The Fourier transform of $u$ on $\R^d$ is $(2\pi)^q$ times the restriction of $\hat w$ to $\R^d\times\{0\}$. Hence $\hat w$ and $\hat u$ have the same radial profile $G$ up to a constant. By \cref{prop:sector}, with $\ell=0$ and $N=d+2q$ in both cases, $G$ is a critical point of \eqref{eq:PtN} with value $\mu$ if and only if $w$ is an eigenfunction on $B^{d+2q}$, and if and only if $u$ is an eigenfunction on $B^d$.
\end{proof}

The Green function of $(-\Delta)^t$ on $B^N$ with Dirichlet conditions is positive by Boggio's formula \cite{Bog05}, \cite[Lemma~2.27]{GGS10}. By Jentzsch's theorem the first eigenvalue is simple and has a positive eigenfunction $w$, which is radial by uniqueness and radially decreasing by \cite{BGW08}. Consequently the function $u$ in \eqref{eq:marginal} is positive in $B^d$. It is radially decreasing, because for fixed $y$ the function $x\mapsto w(x,y)$, extended by zero, is a nonincreasing function of $\abs x$. The eigenvalue of $u$ is $\mu_1(N)$ with $N=d+2(m-t)$. It remains to see that $\mu_1(N)$ is the first eigenvalue in \eqref{eq:shift-real} and that it occurs once. This is part of \cref{thm:interlace}.

\section{Interlacing}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{interlace.pdf}
\caption{The curves $N\mapsto\mu_k(N)^{1/2t}$ for $t=1,2,3$. The curves increase, and the orange path visits $\mu_1(N)$, $\mu_1(N+2)$, $\mu_1(N+4)$, $\mu_2(N)$, $\mu_2(N+2)$, $\mu_2(N+4)$, $\mu_3(N)$ in this order. By \cref{thm:interlace} it always climbs.}
\label{fig:interlace}
\end{figure}

\begin{proof}[Proof of \cref{thm:interlace}]
Write $\alpha_N(G)=\int_0^\infty\rho^{2t+N-1}\abs G^2\dx\rho$ and $\beta_N(G)=\int_0^\infty\rho^{N-1}\abs G^2\dx\rho$. For $\theta>0$ and $\rho>0$, $\rho\ne\theta$,
\begin{equation}\label{eq:sign}
\bigl(\rho^{2t}-\theta^{2t}\bigr)\bigl(\rho^{-2}-\theta^{-2}\bigr)<0 ,
\end{equation}
since one factor increases and the other decreases, and both vanish at $\theta$.

\smallskip
\emph{Step 1. $\mu_k$ is strictly increasing.} Let $N'=N+\sigma$ with $\sigma>0$, let $V$ be the span of the first $k$ eigenfunctions in dimension $N'$ and let $\theta^{2t}=\mu_k(N')$. Every $G\in V$ belongs to $\E_N$ and satisfies $\int(\rho^{2t}-\theta^{2t})\rho^{N'-1}\abs G^2\le0$. If $G\ne0$, then \eqref{eq:sign}, which holds with $\sigma$ in place of $2$ in the second factor, gives
\begin{align*}
\int_0^\infty(\rho^{2t}-\theta^{2t})\,\rho^{N-1}\abs G^2\dx\rho
&=\int_0^\infty(\rho^{2t}-\theta^{2t})\,\rho^{-\sigma}\,\rho^{N'-1}\abs G^2\dx\rho\\
&<\theta^{-\sigma}\int_0^\infty(\rho^{2t}-\theta^{2t})\,\rho^{N'-1}\abs G^2\dx\rho\ \le\ 0 .
\end{align*}
Thus $\alpha_N(G)<\mu_k(N')\,\beta_N(G)$ on $V\setminus\{0\}$, and since $\dim V=k$ is finite, $\mu_k(N)<\mu_k(N')$.

\smallskip
\emph{Step 2. the dimension $N+4$ is a constraint in dimension $N$.} The map $G\mapsto\rho^2G$ is a bijection from $\E_{N+4}$ onto $\{F\in\E_N:F(0)=0\}$, because an even entire function vanishing at $0$ is divisible by $\rho^2$. It satisfies
\[
\alpha_N(\rho^2G)=\alpha_{N+4}(G),\qquad \beta_N(\rho^2G)=\beta_{N+4}(G).
\]
The problem in dimension $N+4$ is therefore the problem in dimension $N$ restricted to a subspace of codimension one, and the min--max principle gives $\mu_k(N)\le\mu_k(N+4)\le\mu_{k+1}(N)$.

\smallskip
\emph{Step 3. no eigenfunction vanishes at the origin.} Let $F\in\E_N$ be an eigenfunction with eigenvalue $\theta^{2t}$ and suppose $F(0)=0$. Then $F/\rho^2\in\E_N$. Testing the eigenvalue equation $\int(\rho^{2t}-\theta^{2t})\rho^{N-1}F\overline G=0$ with $G=F/\rho^2$ and with $G=F$ gives
\[
\int_0^\infty(\rho^{2t}-\theta^{2t})(\rho^{-2}-\theta^{-2})\rho^{N-1}\abs F^2\dx\rho=0,
\]
which contradicts \eqref{eq:sign}. Hence $F(0)\ne0$ for every eigenfunction. If an eigenvalue had two linearly independent eigenfunctions, some combination of them would vanish at $0$. So all $\mu_k(N)$ are simple.

\smallskip
\emph{Step 4. strictness.} Suppose $\mu$ is an eigenvalue in dimension $N$, with eigenfunction $F_0$, and also in dimension $N+4$. By Step~2 there is $F_1\in\E_N$, $F_1\ne0$, $F_1(0)=0$, with $\int(\rho^{2t}-\mu)\rho^{N-1}F_1\overline F=0$ for all $F\in\E_N$ with $F(0)=0$. The same identity holds for $F=F_0$, because $F_0$ is an eigenfunction. These functions together span $\E_N$, since $F_0(0)\ne0$. Hence $F_1$ is an eigenfunction in dimension $N$ that vanishes at $0$, which Step~3 excludes. The sequences $S_t(N)$ and $S_t(N+4)$ are therefore disjoint, and the inequalities of Step~2 are strict. For $N<N'\le N+4$ we conclude $\mu_k(N)<\mu_k(N')\le\mu_k(N+4)<\mu_{k+1}(N)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:first}]
By \eqref{eq:chain}, $\mu_1(N)<\mu_1(N+2)<\mu_1(N+4)$, and every other element of the sequences $S_t(N+2\ell)$ is larger than $\mu_1(N+4)$: the element $\mu_2(N)$ by \eqref{eq:chain}, and the elements of $S_t(N+2\ell)$ with $\ell\ge3$, as well as $\mu_2(N+2\ell)$ with $\ell\ge1$, by monotonicity. \Cref{thm:shift} then gives the first three distinct eigenvalues, with multiplicities $h_{d,0}=1$, $h_{d,1}=d$ and $h_{d,2}=\tfrac12(d-1)(d+2)$. The statements about the eigenfunction were proved in \cref{sec:marginal}.
\end{proof}

\begin{remark}[Common eigenvalues]
By \cref{thm:interlace} the radial spectra $S_t(N)$, $S_t(N+2)$ and $S_t(N+4)$ are pairwise disjoint, so angular degrees that differ by one or two never share an eigenvalue. For $t=1$ and even $N$ this is true for all pairs of degrees: Bourget's hypothesis, proved by Siegel \cite{Sie29}, says that $J_\nu$ and $J_{\nu+r}$ have no common positive zero for integers $\nu\ge0$ and $r\ge1$. If $S_t(N)\cap S_t(N+2r)=\varnothing$ for all $r\ge1$, then every eigenvalue in $\Spec^{(m,t)}(B^d)$, $N=d+2(m-t)$, has multiplicity $h_{d,\ell}$ for a single degree $\ell$. Buoso and Freitas \cite{BF25} raised the possibility of an analogue of Bourget's hypothesis for $t\ge2$.
\end{remark}

\section{The optimal shift for balls}\label{sec:payne-balls}

\subsection{Counting}
Let $1\le t\le m$, $N=d+2(m-t)$, and for $\Lambda>0$ let
\[
n_\ell(\Lambda)=\#\{k:\mu_k(N+2\ell)\le\Lambda\},\qquad
\cN^{(m,t)}_d(\Lambda)=\#\{k:\lam{k}{m,t}(B^d)\le\Lambda\}.
\]
Replacing $m$ by $m+1$ replaces $n_\ell$ by $n_{\ell+1}$. By \cref{thm:shift},
\begin{equation}\label{eq:difference}
\cN^{(m,t)}_d(\Lambda)-\cN^{(m+1,t)}_d(\Lambda)
=\sum_{\ell\ge0}h_{d,\ell}\,n_\ell(\Lambda)-\sum_{\ell\ge0}h_{d,\ell}\,n_{\ell+1}(\Lambda)
=\sum_{\ell\ge0}\bigl(h_{d,\ell}-h_{d,\ell-1}\bigr)n_\ell(\Lambda),
\end{equation}
where $h_{d,-1}=0$. Multiplying \eqref{eq:hgen} by $1-z$ shows that $h_{d,\ell}-h_{d,\ell-1}=h_{d-1,\ell}$ for $d\ge2$. When $\Lambda$ is an eigenvalue of order $(m+1,t)$, then $n_0(\Lambda),n_1(\Lambda)\ge1$ by \cref{thm:interlace}, and the difference is at least $h_{d-1,0}+h_{d-1,1}=d$, in agreement with \cref{thm:circular}.

\begin{proof}[Proof of \cref{thm:payne}]
(i) By \cref{thm:first}, $\lam{1}{m+1,t}(B^d)=\mu_1(N+2)$, and the eigenvalues of order $(m,t)$ up to this number are $\mu_1(N)$, once, and $\mu_1(N+2)$, with multiplicity $d$. Hence $\lam{d+1}{m,t}(B^d)=\mu_1(N+2)<\lam{d+2}{m,t}(B^d)$.

(ii) For $d=1$ only $\ell\in\{0,1\}$ occur, each with multiplicity one. By \eqref{eq:chain} the eigenvalues of order $(m,t)$ are, in increasing order, $\mu_1(N),\mu_1(N+2),\mu_2(N),\mu_2(N+2),\dots$, and those of order $(m+1,t)$ are $\mu_1(N+2),\mu_1(N+4),\mu_2(N+2),\mu_2(N+4),\dots$. Hence
\[
\lam{2j}{m,t}=\mu_j(N+2)=\lam{2j-1}{m+1,t},\qquad
\lam{2j}{m+1,t}=\mu_j(N+4)<\mu_{j+1}(N)=\lam{2j+1}{m,t}. \qedhere
\]
\end{proof}

The argument uses \cref{prop:sector,thm:interlace} only, so \cref{thm:payne} holds for all real orders $m\ge t>0$ with the eigenvalues defined by \eqref{eq:weak}.

\begin{corollary}[Larger increments]\label{cor:steps}
Let $d\ge2$, $r\ge1$ and $s_r=\sum_{\ell=1}^rh_{d,\ell}=\binom{r+d-1}{d-1}+\binom{r+d-2}{d-1}-1$. Then
\[
\lam{k+s_r}{m,t}(B)\ \le\ \lam{k}{m+r,t}(B)\qquad\text{for every }k\ge1 .
\]
\end{corollary}
\begin{proof}
As in \eqref{eq:difference}, $\cN^{(m,t)}_d-\cN^{(m+r,t)}_d=\sum_{\ell\ge0}(h_{d,\ell}-h_{d,\ell-r})n_\ell$ with $h_{d,j}=0$ for $j<0$, and all coefficients are nonnegative. Let $\Lambda=\lam{k}{m+r,t}(B^d)$. Then $\Lambda\ge\mu_1(N+2r)$, so $n_\ell(\Lambda)\ge1$ for $0\le\ell\le r$, and the difference is at least $\sum_{\ell=0}^rh_{d,\ell}-h_{d,0}=s_r$.
\end{proof}

For $r=1$ this is \cref{thm:circular}(ii). By \cref{thm:first} the shift $s_2$ is also the largest possible for $r=2$. For general $r$, higher radial modes can intervene.

\begin{theorem}[Optimal shifts for all increments]\label{opt}
Let $d\ge2$, $m\ge t>0$ real, $r\ge1$ integral and $N=d+2(m-t)$. The largest integer $s$ such that $\lam{k+s}{m,t}(B^d)\le\lam{k}{m+r,t}(B^d)$ for every $k$ is
\[
 s=\cN_d^{(m,t)}(\mu_1(N+2r))-1 .
\]
For fixed $m,t,d$ with $t$ integral, $s\sim(2\pi)^{-d}\omega_d^2 r^d$ as $r\to\infty$, where $\omega_d$ is the volume of the unit ball.
\end{theorem}
\begin{proof}
The counting difference in the preceding proof is nondecreasing in the threshold since every coefficient is nonnegative. Its least value at a new eigenvalue is attained at the first one, which is simple by \cref{prop:sector,thm:interlace}. This gives the stated shift and $k=1$ forbids any larger one. For the asymptotic, the Bessel enclosures of \cref{prop:bessel} and $j_{\nu,1}/\nu\to1$ give $\mu_1(N+2r)^{1/(2t)}\sim r$. Apply the estimate for $D_d$ in \cref{cor:growing} below.
\end{proof}
For fixed $r\ge3$ and $m=t+q$ with $q$ fixed integral, \cref{thm:large} gives $\mu_2(N)<\mu_1(N+2r)$ for all large integral $t$. The left side grows relative to $\mu_1(N)$ as $t^2$, the right side as $t^r$. Thus $s$ can strictly exceed $s_r$.

\subsection{The equatorial ball}
The coefficients $h_{d-1,\ell}$ in \eqref{eq:difference} are the multiplicities of a problem on a ball of dimension $d-1$. The dimensions match as well, since $N+2\ell=(d-1)+2\ell+2\bigl(m+\tfrac12-t\bigr)$. Together with \eqref{eq:shift-real} for $n=d-1$ and $p=m+\frac12$ this proves the following identity.

\begin{theorem}[Equatorial ball]\label{thm:equator}
For $d\ge2$ and $1\le t\le m$,
\[
\Spec^{(m,t)}(B^d)=\Spec^{(m+1,t)}(B^d)\ \uplus\ \Spec^{(m+\frac12,t)}(B^{d-1}).
\]
\end{theorem}

Thus the number of eigenvalues that are lost below $\Lambda$ when the order increases from $2m$ to $2m+2$ is the number of eigenvalues at most $\Lambda$ of the problem of intermediate order $2m+1$ on the equatorial ball.

\section{Bessel enclosures and growing shifts}\label{sec:bessel}

Let $j_{\nu,k}$ be the $k$th positive zero of $J_\nu$ for $\nu\ge-\frac12$. For $t=1$ the radial problem is Bessel's equation and $\mu_k(N)=j_{N/2-1,k}^2$ for every real $N\ge1$.

Here is a justification in nonintegral dimension. Use the Hankel transform of order $\nu=N/2-1$ in radial normalization,
\[
 \mathcal H f(\rho)=\int_0^\infty f(r)(r\rho)^{-\nu}J_\nu(r\rho)r^{N-1}\,dr .
\]
By Hankel inversion and Plancherel this is a unitary involution in $L^2(r^{N-1}\,dr)$, including the cosine transform at $N=1$. Its transforms of smooth even functions supported in $(-1,1)$ are dense in $\E_N$ for the form norm at $t=1$. To see this, dilate any admissible $G$ to $G((1-\epsilon)\rho)$ and multiply by $\widehat\varphi(\epsilon\rho/2)$, with $\varphi$ smooth, even, supported in $(-1,1)$ and its Fourier transform normalized at zero. Dilation continuity and dominated convergence give form convergence. The products are Schwartz functions on the line by the one-dimensional Paley--Wiener theorem. By \cref{lem:pw} and scaling, they are Fourier profiles of smooth radial functions supported strictly inside a ball of any integer dimension $D>N$. The identity
\[
 x^{-\alpha}J_\alpha(x)=
 \frac{2^{1-\alpha+\nu}}{\Gamma(\alpha-\nu)}
 \int_0^1 (sx)^{-\nu}J_\nu(sx)s^{2\nu+1}(1-s^2)^{\alpha-\nu-1}\,ds,
 \qquad\alpha=D/2-1,
\]
obtained by integrating the series, writes each profile as $\mathcal H f$. Indeed the new radial function is a constant times $\int_0^\infty F(\sqrt{r^2+y})y^{\alpha-\nu-1}\,dy$ for the old one $F$. It is smooth, even and supported strictly inside the unit interval. Conversely the transform of every such test function is admissible by the Bessel series and integration by parts in the radial Laplacian.

On these tests the two integrals in \eqref{eq:PtN} are $\int_0^1 |f'|^2r^{N-1}\,dr$ and $\int_0^1 |f|^2r^{N-1}\,dr$, by the Bessel equation. The eigenfunction equation gives the regular solution $r^{-\nu}J_\nu(\sqrt\mu\,r)$ up to a constant. Indeed testing with functions constant near zero forces $\lim_{r\downarrow0}r^{N-1}f'(r)=0$, excluding the second solution, including the logarithmic one. The trace vanishes at 1. Conversely each regular solution vanishing there lies in the form closure by cutoff and satisfies the weak equation. This proves the zero formula.

\begin{proposition}\label{prop:bessel}
Let $t\ge1$ be an integer, $N\ge1$ real and $\nu=\tfrac N2-1$. Then
\[
j_{\nu,k}^{\,2t}\ \le\ \mu_k(N)\ \le\ j_{\nu+t-1,k}^{\,2t}\qquad(k\ge1),
\]
with strict inequalities for $t\ge2$. Consequently the eigenvalues of \eqref{eq:problem} on $B^d$ with angular degree $\ell$ lie between $j_{\nu,k}^{2t}$ and $j_{\nu+t-1,k}^{2t}$ with $\nu=\tfrac d2-1+\ell+m-t$.
\end{proposition}
\begin{proof}
For $G\in\E_N$ let $M_i=\int_0^\infty\rho^{2i+N-1}\abs G^2\dx\rho$, $0\le i\le t$. By the Cauchy--Schwarz inequality $M_i^2\le M_{i-1}M_{i+1}$, so $M_1/M_0\le M_2/M_1\le\dots\le M_t/M_{t-1}$ and
\begin{equation}\label{eq:moments}
\Bigl(\frac{M_1}{M_0}\Bigr)^t\ \le\ \frac{M_t}{M_0}\ \le\ \Bigl(\frac{M_t}{M_{t-1}}\Bigr)^t .
\end{equation}
The quotient $M_1/M_0$ is \eqref{eq:PtN} for the order $1$ in dimension $N$, with eigenvalues $j_{\nu,k}^2$. The quotient $M_t/M_{t-1}$ is \eqref{eq:PtN} for the order $1$ in dimension $N+2t-2$, with eigenvalues $j_{\nu+t-1,k}^2$. Inserting \eqref{eq:moments} into the min--max principle proves the enclosure. For $t\ge2$ the inequalities in \eqref{eq:moments} are strict for every $G\neq0$, and the maxima over finite-dimensional spaces are attained, so the enclosure is strict.
\end{proof}

For $k=1$ and $\ell=0$ the upper bound is contained in \cite[Theorem~3.1]{BF25}.

\begin{corollary}[Growing shift]\label{cor:growing}
Let $d\ge2$ and let $1\le t\le m$ be integers. As $\Lambda\to\infty$,
\[
\cN^{(m,t)}_d(\Lambda)-\cN^{(m+1,t)}_d(\Lambda)
=(2\pi)^{1-d}\,\omega_{d-1}^2\,\Lambda^{\frac{d-1}{2t}}+O\bigl(\Lambda^{\frac{d-2}{2t}}\bigr).
\]
Hence $\lam{k+r_k}{m,t}(B^d)\le\lam{k}{m+1,t}(B^d)$ for a sequence $r_k$ with
\[
r_k\ \sim\ \omega_{d-1}^{2}\;\omega_d^{-2+2/d}\;k^{\,1-1/d}\qquad(k\to\infty).
\]
\end{corollary}
\begin{proof}
For $\nu\ge-\frac12$ let $b(\nu,R)=\#\{k:j_{\nu,k}\le R\}$. This is nonincreasing in $\nu$, zero for $\nu\ge R$, at most $C(1+R)$, and $R/\pi+O_\nu(1)$ for fixed $\nu$. For $\sigma\ge0$ put
\[
D_n(\sigma,R)=\sum_{\ell\ge0}h_{n,\ell}\,b\bigl(\tfrac n2-1+\ell+\sigma,R\bigr).
\]
The number $D_n(0,R)$ counts the Dirichlet eigenvalues of $-\Delta$ on $B^n$ up to $R^2$, so $D_n(0,R)=(2\pi)^{-n}\omega_n^2R^n+O(R^{n-1})$ by Weyl's law. For $n\ge2$, shifting the summation index as in \eqref{eq:difference} gives
\[
D_n(\sigma,R)-D_n(\sigma+1,R)=\sum_{\ell\ge0}h_{n-1,\ell}\,b\bigl(\tfrac n2-1+\ell+\sigma,R\bigr)=O(R^{n-1}),
\]
because $h_{n-1,\ell}=O(\ell^{n-3})$ for $n\ge3$, only $\ell\in\{0,1\}$ contribute for $n=2$, and the terms with $\ell>R$ vanish. For $n=1$ both $D_1(0,R)$ and $D_1(\sigma,R)$ are $2R/\pi+O(1)$. By monotonicity in $\sigma$ it follows that $D_n(\sigma,R)=(2\pi)^{-n}\omega_n^2R^n+O(R^{n-1})$ for every fixed $\sigma\ge0$.

By \cref{prop:sector,prop:bessel}, the counting function of $\Spec^{(p,t)}(B^n)$ at $\Lambda=R^{2t}$ lies between $D_n(p-t+t-1,R)$ and $D_n(p-t,R)$ for every real $p\ge t$. With $n=d-1$ and $p=m+\frac12$, \cref{thm:equator} gives the first claim. With $n=d$ and $p=m+1$ we obtain $k\sim(2\pi)^{-d}\omega_d^2\Lambda^{d/2t}$ for $\Lambda=\lam{k}{m+1,t}(B^d)$. Since $\cN^{(m,t)}_d(\Lambda)\ge k+r_k$ with $r_k$ equal to the difference of the two counting functions at $\Lambda$, the second claim follows by eliminating $\Lambda$.
\end{proof}

The asymptotic size of $r_k$ is the same for all $m$ and $t$. For the disc it is asymptotic to $\frac4\pi\sqrt k$. For $m=t=1$ the first formula agrees with the two-term Weyl asymptotics of the membrane and buckling problems on balls \cite{BLPS21}, and the constant $\omega_{d-1}$ is the volume of the equatorial ball in \cref{thm:equator}.

\section{Large order}

In this section $t\ge1$ and $N\ge1$ are integers and $b=\frac N2$.

\begin{proposition}\label{prop:gamma}
Let $N\ge1$ and $n\ge0$ be fixed integers. As $t\to\infty$,
\begin{multline}\label{eq:gamma}
\mu_{n+1}(N)=\bigl(1+O(t^{-2})\bigr)\;\frac{4^t\;\Gamma(t+n+1)^2\,\Gamma(t+n+b)^2}{n!\;\Gamma(n+b)\,\Gamma(t+2n+b)\,\Gamma(t+2n+b+1)}\\
\times\;\frac{\Gamma(2t+2n+b)\,\Gamma(2t+2n+b+1)}{\Gamma(2t+n+1)\,\Gamma(2t+n+b)} .
\end{multline}
For $n=0$ the right side without the factor $1+O(t^{-2})$ is an upper bound for $\mu_1(N)$ for every $t\ge1$.
\end{proposition}

The idea is that the problem $(-\Delta)^tu=\lambda(1-\abs x^2)^{-t}u$, which has a weight on the right side, is solved by Jacobi polynomials. This gives a series for the inverse of $(-\Delta)^t$ whose terms decrease by factors $t^{-2}$, so that the eigenvalues can be read off one after the other.

\begin{proof}
Let $T$ be the inverse of $(-\Delta)^t$ on $B^N$ with Dirichlet conditions, restricted to radial functions, and let $\tau_1\ge\tau_2\ge\cdots$ be its eigenvalues, so that $\mu_{n+1}(N)=1/\tau_{n+1}$. Norms and inner products are those of $L^2(B^N)$.

\smallskip
\emph{Step 1. a series for $T$.} Let $p_0,p_1,\dots$ be the polynomials in $\abs x^2$, with $p_n$ of degree $n$ in $\abs x^2$, that are orthonormal for the weight $(1-\abs x^2)^t$ on $B^N$, and let $f_n=(1-\abs x^2)^tp_n\in H^t_0(B^N)$. The map
$p\mapsto(-\Delta)^t\bigl((1-\abs x^2)^tp\bigr)$ sends polynomials of degree at most $n$ in $\abs x^2$ to polynomials of the same kind, and
\[
\int_{B^N}(1-\abs x^2)^t\,\tilde p\;(-\Delta)^t\bigl((1-\abs x^2)^tp\bigr)=a_t\bigl((1-\abs x^2)^tp,\,(1-\abs x^2)^t\tilde p\bigr)
\]
is symmetric in $p$ and $\tilde p$. Hence it is diagonal in the basis $(p_n)$. Its eigenvalues are the factors by which it multiplies leading coefficients. Since $-\Delta\abs x^{2j}=-4j(j+b-1)\abs x^{2j-2}$,
\begin{equation}\label{eq:lambda}
(-\Delta)^tf_n=\lambda_n\,p_n,\qquad \lambda_n=\prod_{j=n+1}^{n+t}4j(j+b-1)=4^t\,\frac{\Gamma(t+n+1)\,\Gamma(t+n+b)}{n!\,\Gamma(n+b)} .
\end{equation}
Thus $Tp_n=\lambda_n^{-1}f_n$. For a polynomial $g$ in $\abs x^2$ the coefficient of $p_n$ in $g$ is $\int(1-\abs x^2)^tp_ng=\langle g,f_n\rangle$, and therefore
\begin{equation}\label{eq:series}
Tg=\sum_{n\ge0}\lambda_n^{-1}\,\langle g,f_n\rangle\,f_n .
\end{equation}
Because $\norm{f_n}^2=\int(1-\abs x^2)^{2t}p_n^2\le1$ and $\sum\lambda_n^{-1}<\infty$, this holds for all radial $g\in L^2(B^N)$.

\smallskip
\emph{Step 2. bounds for $\tau_{n+1}$.} Let $V_n$ be the span of $f_0,\dots,f_{n-1}$ and let $\varrho_n$ be the square of the distance from $f_n$ to $V_n$. If $g\perp V_n$ and $\norm g=1$, then $\langle g,f_n\rangle^2\le\varrho_n$. By \eqref{eq:series} and the min--max principle,
\begin{equation}\label{eq:upper-tau}
\tau_{n+1}\ \le\ \frac{\varrho_n}{\lambda_n}+\sum_{j>n}\frac1{\lambda_j}.
\end{equation}
Conversely let $\mathcal G=(\langle f_i,f_j\rangle)_{0\le i,j\le n}$. For $g\in V_{n+1}$ and $v_j=\langle g,f_j\rangle$ we have $\norm g^2=v^{\mathsf T}\mathcal G^{-1}v$, and by the Cauchy--Schwarz inequality
\[
v^{\mathsf T}\mathcal G^{-1}v\ \le\ \Bigl(\sum_{j\le n}\abs{v_j}\,(\mathcal G^{-1})_{jj}^{1/2}\Bigr)^2\ \le\ \sum_{j\le n}\frac{v_j^2}{\lambda_j}\ \sum_{j\le n}\lambda_j(\mathcal G^{-1})_{jj}\ \le\ \langle Tg,g\rangle\sum_{j\le n}\lambda_j(\mathcal G^{-1})_{jj}.
\]
Since $\dim V_{n+1}=n+1$ and $(\mathcal G^{-1})_{nn}=1/\varrho_n$, this gives
\begin{equation}\label{eq:lower-tau}
\frac1{\tau_{n+1}}\ \le\ \frac{\lambda_n}{\varrho_n}+\sum_{j<n}\lambda_j\,(\mathcal G^{-1})_{jj} .
\end{equation}

\smallskip
\emph{Step 3. the limit $t\to\infty$.} From \eqref{eq:lambda},
\[
\frac{\lambda_{j+1}}{\lambda_j}=\Bigl(1+\frac t{j+1}\Bigr)\Bigl(1+\frac t{j+b}\Bigr)\ \ge\ \Bigl(1+\frac1{j+b+1}\Bigr)^2 .
\]
For fixed $j$ this ratio is of order $t^2$. Multiplying the lower bounds shows that $\lambda_{n+1}/\lambda_j\le\bigl(\frac{n+b+2}{j+b+1}\bigr)^2$ for $j>n$, so $\sum_{j>n}\lambda_j^{-1}=O(\lambda_{n+1}^{-1})=O(t^{-2}\lambda_n^{-1})$. In the variable $y=t\abs x^2$ the weights $(1-\abs x^2)^t$ and $(1-\abs x^2)^{2t}$ converge to $e^{-y}$ and $e^{-2y}$. Therefore $\mathcal G$ converges to the matrix with entries $\int_0^\infty l_i(y)\,l_j(y)\,y^{b-1}e^{-2y}\dx y$, where $l_0,l_1,\dots$ are the orthonormal polynomials for the weight $y^{b-1}e^{-y}$. This matrix is invertible, so $\varrho_n$ and the numbers $(\mathcal G^{-1})_{jj}$ stay between positive constants, and \eqref{eq:upper-tau}, \eqref{eq:lower-tau} give
\[
\mu_{n+1}(N)=\bigl(1+O(t^{-2})\bigr)\,\frac{\lambda_n}{\varrho_n}.
\]
For $n=0$ the last sum in \eqref{eq:lower-tau} is empty, and $\mu_1(N)\le\lambda_0/\varrho_0$ for every $t$.

\smallskip
\emph{Step 4. the distance.} Let $H_n(\gamma)$ be the square of the norm, for the weight $(1-\abs x^2)^\gamma$ on $B^N$, of the monic polynomial of degree $n$ in $\abs x^2$ that is orthogonal to all polynomials of lower degree. The leading coefficient of $p_n$ is $H_n(t)^{-1/2}$, and $\varrho_n$ is the square of the distance of $p_n$ from the polynomials of lower degree for the weight $(1-\abs x^2)^{2t}$. Hence $\varrho_n=H_n(2t)/H_n(t)$. The classical norm of the Jacobi polynomials gives, with a factor $c_N$ that depends on $N$ only,
\[
H_n(\gamma)=c_N\,\frac{n!\;\Gamma(n+b)\,\Gamma(n+\gamma+1)\,\Gamma(n+b+\gamma)}{\Gamma(2n+b+\gamma)\,\Gamma(2n+b+\gamma+1)} .
\]
Inserting this and \eqref{eq:lambda} in $\lambda_nH_n(t)/H_n(2t)$ yields \eqref{eq:gamma}.
\end{proof}

\begin{proof}[Proof of \cref{thm:large}]
By \cref{thm:shift} the eigenvalue in question is $\mu_{n+1}(N)$ with $N=d+2q+2\ell$, so that $b=\beta+\ell$. By Stirling's formula the quotient in \eqref{eq:gamma} equals
\[
\Bigl(1+O\bigl(\tfrac1t\bigr)\Bigr)\,\frac{2^{b+1}\pi\,t^b}{n!\,\Gamma(n+b)}\Bigl(\frac{2t}e\Bigr)^{2t}(2t)^{2n},
\]
and $\Gamma(n+b)=\Gamma(\beta)\,(\beta)_{\ell+n}$. This is \eqref{eq:large}.
\end{proof}

The approximation \eqref{eq:gamma} is accurate for small orders as well. For $\Delta^2$ on $B^3$, that is $t=2$ and $N=3$, the quotient of Gamma functions exceeds the first eigenvalue $237.72\ldots$ by $4.1$ percent, and for $t=8$ by $0.64$ percent.

For the finite Ritz spaces in \texttt{check\_spectra.py} the first nine membrane comparisons also hold on a triangle and on boxes in two and three dimensions. Both members of these numerical comparisons are variational upper bounds for their respective eigenvalues.

\section{An open question}

By \cref{thm:trace} the inequality \eqref{eq:conj} can fail for a centrally symmetric set only if $k$ is even and half of the first $k$ eigenfunctions of order $(m+1,t)$ are even. On an interval this happens for all even $k$, and the inequality fails for all of them.

\begin{question}
Let $d\ge2$, let $\Omega\subset\R^d$ be an open set of finite measure and let $k$ be even. Is $\lambda_{k+1}(\Omega)\le\Lambda_k(\Omega)$?
\end{question}

\section*{Acknowledgment}
AI assistance contributed to the mathematical analysis, drafting and revision of this paper.

\end{document}